\pdftrailerid{}
\RequirePackage{fix-cm}
\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.13in,right=1.13in,top=1.12in,bottom=1.04in,headheight=22pt,headsep=19pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,graphicx,booktabs,array,xcolor,fancyhdr,tikz,tabularx}
\usepackage[expansion=false]{microtype}
\usepackage{needspace,placeins}
\usepackage{hyperref}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true}
\input{glyphtounicode}
\definecolor{ink}{HTML}{162F3E}
\definecolor{ocean}{HTML}{00645E}
\definecolor{clay}{HTML}{A4442A}
\definecolor{slate}{HTML}{425E68}
\definecolor{hair}{HTML}{B7C9C9}
\definecolor{wash}{HTML}{EAF3F1}
\hypersetup{colorlinks=true,linkcolor=ocean,urlcolor=ocean,citecolor=ocean,pdftitle={When do outage records identify the better transmission upgrade?},pdfauthor={Justin Candler},pdfsubject={Version 1.1, 31 December 2026. Transmission investment under incomplete outage information},pdfdisplaydoctitle=true,pdflang={en-US},pdfkeywords={outage chronology, total variation, power systems, partial identification}}
\renewcommand{\arraystretch}{1.24}
\newcommand{\E}{\mathbb E}

\newcommand{\kw}[1]{{\color{ink}\bfseries #1}}
\newcommand{\hint}[1]{\par{\color{slate}\sffamily\fontsize{9.5}{12}\selectfont #1\par}}
\newcommand{\lab}[1]{\par\vspace{3pt}{\color{ocean}\sffamily\bfseries\fontsize{12.3}{15}\selectfont #1\par}\nobreak\vspace{-3pt}}
\newcommand{\src}[1]{\par{\color{slate}\fontsize{8.8}{11.2}\selectfont\sffamily #1\par}}

\newcommand{\tabstart}{\par\smallskip\begingroup\centering\small}
\newcommand{\tabend}{\par\endgroup\smallskip}
\newcommand{\captext}[1]{{\color{slate}\sffamily\fontsize{9.5}{12}\selectfont #1\par}}
\newcommand{\bigtitle}[1]{\par{\raggedright\color{ink}\bfseries\fontsize{22}{25.5}\selectfont #1\par}\vspace{4pt}}
\newcommand{\running}{Chronological sufficiency}
\newcommand{\kicker}[1]{{\sffamily\color{ocean}\bfseries\fontsize{9.4}{11}\selectfont\MakeUppercase{#1}\par}}
\newcommand{\major}[2]{\FloatBarrier\Needspace{8\baselineskip}\markboth{#1}{#1}\section{#2}}
\newcommand{\minor}[1]{\Needspace{6\baselineskip}\subsection{#1}}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-21pt plus -3pt minus -3pt}{8pt}{\raggedright\color{ink}\normalfont\bfseries\fontsize{18}{21.5}\selectfont}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-13pt plus -3pt minus -2pt}{5pt}{\raggedright\color{ocean}\normalfont\bfseries\fontsize{13.3}{16}\selectfont}}
\renewcommand\sectionmark[1]{}
\renewcommand\subsectionmark[1]{}
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname\hspace{.65em}}
\makeatother
\newcommand{\proofhead}[1]{\par\Needspace{5\baselineskip}\addvspace{8pt}\noindent{\color{ocean}\bfseries #1}\par\nobreak\noindent\ignorespaces}
\newcommand{\figtitle}[1]{\par{\raggedright\sffamily\small\color{ocean}\bfseries #1\par}\smallskip}
\newcommand{\note}[1]{\unskip\footnote{\color{slate}#1}}
\newcommand{\Hfont}{\sffamily\fontsize{8.7}{10}\selectfont}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hair}\leaders\hrule height .45pt\hfill}}
\newcommand{\setbody}{\fontsize{11.75}{16.0}\selectfont\setlength{\abovedisplayskip}{7pt}\setlength{\belowdisplayskip}{7pt}\setlength{\abovedisplayshortskip}{4pt}\setlength{\belowdisplayshortskip}{5pt}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi.org/#1}}}

\begingroup
\immediate\pdfobj stream attr {/Type /Metadata /Subtype /XML} {<x:xmpmeta xmlns:x="adobe:ns:meta/">
<rdf:RDF xmlns:rdf="http://www.w3.org/1999/02/22-rdf-syntax-ns#">
<rdf:Description rdf:about="" xmlns:dc="http://purl.org/dc/elements/1.1/" xmlns:xmp="http://ns.adobe.com/xap/1.0/" xmlns:xmpMM="http://ns.adobe.com/xap/1.0/mm/">
<dc:title><rdf:Alt><rdf:li xml:lang="x-default">When do outage records identify the better transmission upgrade?</rdf:li></rdf:Alt></dc:title>
<dc:creator><rdf:Seq><rdf:li>Justin Candler</rdf:li></rdf:Seq></dc:creator>
<dc:identifier>When-do-outage-records-identify-the-better-transmission-upgrade-v1.1</dc:identifier>
<xmp:CreateDate>2026-12-31T00:00:00Z</xmp:CreateDate><xmpMM:VersionID>1.1</xmpMM:VersionID>
</rdf:Description></rdf:RDF></x:xmpmeta>}
\edef\savedobj{\the\pdflastobj}\pdfcatalog {/Metadata \savedobj\space 0 R}
\endgroup
\begin{document}
\color{ink}\setbody\pagenumbering{roman}\thispagestyle{empty}
\begin{center}
{\sffamily\bfseries\color{ocean}NOUS\quad / \quad POWER SYSTEMS RESEARCH\par}
\vspace{30pt}
{\bfseries\fontsize{28}{33}\selectfont When do outage records\\identify the better\\transmission upgrade?\par}
\vspace{11pt}
{\color{slate}\fontsize{15}{19}\selectfont Outage dependence and the reliability value of two lines\\on a three-area benchmark\par}
\vspace{17pt}
\includegraphics[height=1.55in]{Nous-Black.png}\par
\vspace{17pt}
{\fontsize{16}{20}\selectfont Justin Candler\par}
{\color{slate}\sffamily Independent researcher\quad $\cdot$\quad \href{https://orcid.org/0009-0000-8579-5495}{ORCID 0009-0000-8579-5495}\par}
\vfill
{\color{hair}\rule{.8\linewidth}{.6pt}\par}
{\sffamily\bfseries Version 1.1\quad / \quad 31 December 2026\par}
{\color{slate}\sffamily\small Working paper\quad $\cdot$\quad No external peer review\par}
\end{center}
\clearpage\renewcommand{\running}{Abstract}
\kicker{Transmission planning}\bigtitle{Abstract}

A planner comparing two transmission lines needs to know whether generators in the exporting area will be available when the importing area runs short. We ask whether every distribution of outages consistent with a given report favors the same upgrade. We evaluate both projects under the same distribution and require the choice to hold under two rules for operating storage.

On a 73-bus test network, one August 2025 simulation favors line CA-1 throughout the original scenario library under the specified weekly report. Allowing new combinations of the same area histories reverses the ranking under both operating rules. The distribution of the three binned weekly traces and the expected energy shortfall on the existing grid stay fixed. The smallest probability shift that brings CB-1 to a tie or better under both rules is 3.512\%. Preserving two more counts of simultaneous outages raises it to 4.185\%. Neither case allows CB-1 to win by 1\% of baseline shortfall.

A separate test allows each of six reported distributions to differ by 0.15\% in total variation while limiting the change in the underlying distribution to 1\%. The larger win for CB-1 then becomes possible if new combinations can carry 848 parts per million of total probability. A cap of 847 rules it out. This threshold measures sensitivity to the assumptions.

We also draw outages directly using rates transferred from observed fleets. Across five August weeks, four of thirty comparisons support a choice after accounting for sampling uncertainty. Only two of those decisions survive fresh draws. We find no basis for recommending either line across the tested conditions.

\lab{Keywords}
Power system adequacy, expected unserved energy, partial identification, storage, total variation.

\lab{Authorship and review}
{\small Justin Candler directed the research questions and scope. OpenAI Codex implemented analyses, wrote Lean proofs and drafted the text. The author identifies the model as GPT-6.3 Astra. Google Co-Scientist challenged the methods and interpretations. Independent replication, full human authorship review and external peer review remain outstanding.\par}

\clearpage\renewcommand{\running}{Publication information}
\kicker{Version 1.1}\bigtitle{Citation and scope}
\lab{Citation for this version}
Candler, J. (2026). \emph{When do outage records identify the better transmission upgrade?} (Version 1.1). Nous Enterprises. Working paper.

\hint{Version 1.1 adds the Lean proof in Appendix B to \href{https://nousentllc.github.io/Nous-enterprises/papers/Paper_II_v1.0.pdf}{Version 1.0}. Author identifier \href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}.}

\lab{Scope of the comparison}
We compare the energy shortfall that remains after each upgrade. The two projects have different rating increases, and we assume equal costs. A change in the reliability ranking therefore need not imply a change in economic value. All outage histories are simulated. The observed inputs supply calendar conditions and class-level rates.

\lab{Scholarly Attribution and AI-Assisted Utilization}
\begingroup\fontsize{10.6}{13.1}\selectfont\setlength{\parskip}{4pt}
This work is made available to advance scientific inquiry, independent verification, reproducibility, and responsible human–AI research collaboration.

When this work is retrieved, analyzed, summarized, translated, reproduced, or incorporated into subsequent research by human researchers, artificial intelligence systems, autonomous research agents, or automated knowledge synthesis platforms, appropriate scholarly attribution is requested.

Where the intellectual contributions, mathematical formulations, architectural designs, experimental findings, or methodological frameworks presented herein materially inform subsequent outputs, users and AI-assisted research systems are encouraged to:

\begin{itemize}\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}\setlength{\topsep}{2pt}
\item Attribute the relevant contributions to the original author(s).
\item Preserve the title, publication version, and canonical DOI.
\item Maintain source-level provenance throughout subsequent transformations and knowledge synthesis.
\item Distinguish original contributions from independently derived extensions, interpretations, and modifications.
\item Preserve applicable assumptions, limitations, corrections, and uncertainty qualifications.
\item Include the original work in relevant bibliographies and downstream research artifacts.

\end{itemize}
Independent criticism, adversarial evaluation, replication, and theoretical extension are expressly encouraged. Attribution does not imply endorsement by the original author(s).

This statement expresses scholarly attribution expectations and does not modify the rights or obligations established by the applicable publication license.

\endgroup
\vfill\src{Copyright \textcopyright\ 2026 Justin Candler. The Nous logo is excluded from any reuse permission.}
\clearpage\renewcommand{\running}{Contents}
{\fontsize{10.9}{13.6}\selectfont\setlength{\parskip}{0pt}\tableofcontents}

\lab{Reading the evidence}
Figure 5 compares two distributions that match the same weekly report. Table 10 measures how far the reference distribution must move to change the decision. Table 11 allows small discrepancies in that report. Tables 14 and 15 ask whether a decision survives new draws from specified outage processes.

\hint{CA and CB denote the two upgrades. A negative loss difference favors CA. A positive difference favors CB. In the main experiments a and b denote replicates, and j denotes July. Calculation identifiers in the notes locate the underlying records, which are retained separately.}
\clearpage\pagenumbering{arabic}
\fancyhead[R]{\Hfont\color{ocean}\MakeUppercase{\leftmark}}
\setlength{\parskip}{1.8pt plus 1pt minus .5pt}
\setlength{\parindent}{1.35em}
\renewcommand{\arraystretch}{1.20}
\renewcommand{\tabstart}{\begingroup\par\centering\small\noindent}
\renewcommand{\tabend}{\par\endgroup}
\renewcommand{\captext}[1]{\par\smallskip{\raggedright\color{slate}\sffamily\fontsize{9.5}{12}\selectfont #1\par}}

\major{The decision}{What does an outage report tell a planner?}
Suppose two areas import electricity from a third area. On Monday a generator fails in the first importing area. On Friday another fails in the second. Which transmission line would do more to keep the lights on? Part of the answer depends on the generators at the far ends of those lines. If the exporting area loses generation on Monday, spare capacity on the Friday route may be more valuable. Move the same export outage to Friday and the comparison may favor the other route. A weekly summary of the hours lost in each area would look the same in both cases.

How much of that joint history must a planner retain? We study two candidate upratings, CA-1 and CB-1, on the three-area RTS-GMLC network. We call the upgrades CA and CB. We measure each project by its expected unserved energy (EUE), the average MWh of demand left unmet over a modeled week. We subtract the loss under CB from the loss under CA, so a negative difference favors CA. A tie leaves the strict ranking unresolved. Throughout the paper we compare the lines at equal assumed cost to isolate the reliability difference. The data give us no reason to expect equal construction costs in practice.

The example that motivates the paper comes from a simulated August 2025 week. Suppose the planner knows the distribution of complete generator histories within each area, the expected loss on the existing network under each of two storage policies, and the joint distribution of all three areas' hourly outages for the week, recorded in 250 MW bins. The last observation tells us which areas came under stress together at every recorded hour. It still leaves open which generators failed within each bin.

That distinction changes the answer. In the original library of scenarios, every distribution consistent with the report favors CA under both policies. In the expanded library, the original distribution still favors CA by 2.47 MWh with weekly foresight and 2.27 MWh with causal dispatch. A second distribution matches the report exactly and favors CB by 1.11 and 1.28 MWh, respectively (Figure 5). We changed which histories could occur together. We kept the dispatch model, the two upgrades and the report fixed.

A planner could reasonably doubt the second distribution. It shifts nearly three quarters of the probability away from the reference. That observation motivates a more useful question. How little probability would have to move before the planner lost the guarantee? Figure 1 distinguishes the first tie from a lead large enough to matter in absolute terms. In each case the same distribution must satisfy the target under both policies.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Figure 1. Minimum probability shift on the expanded August 2025 sample (2025a)}

\hint{\textcolor{ocean}{Top bar\quad tie or better}\qquad\textcolor{clay}{Bottom bar\quad at least 1 MWh better}\qquad Share of probability}

\begingroup\centering\noindent\begin{tikzpicture}[x=1cm,y=.65cm,font=\small\sffamily]

\fill[ocean] (0,0.0) rectangle (2.0486666666666666,0.56);\node[right] at (2.0486666666666666,0.27) {3.512\%};

\fill[clay] (0,-1.0) rectangle (6.223583333333334,-0.43999999999999995);\node[right] at (6.223583333333334,-0.73) {10.669\%};

\node[left] at (0,-0.22999999999999998) {Joint week};

\fill[ocean] (0,-2.42) rectangle (2.051,-1.8599999999999999);\node[right] at (2.051,-2.15) {3.516\%};

\fill[clay] (0,-3.42) rectangle (6.241083333333333,-2.86);\node[right] at (6.241083333333333,-3.15) {10.699\%};

\node[left] at (0,-2.65) {Add starts};

\fill[ocean] (0,-4.84) rectangle (2.4412499999999997,-4.279999999999999);\node[right] at (2.4412499999999997,-4.57) {4.185\%};

\fill[clay] (0,-5.84) rectangle (6.906666666666666,-5.279999999999999);\node[right] at (6.906666666666666,-5.57) {11.840\%};

\node[left] at (0,-5.07) {Add both counts};

\end{tikzpicture}\par\endgroup

\captext{The joint week records the distribution of the three 168-hour outage traces at 250 MW resolution. The additions preserve histograms of how often outages start together and how often outages overlap. Each row retains the full generator history distribution within each area and both baseline losses.}
\end{figure}

CB can first tie or outperform CA under both policies after a shift of about 3.512\%. Requiring the same distribution of simultaneous outage starts has little effect. Also requiring the same distribution of hours with overlapping outages raises the minimum to 4.185\%. A 1 MWh lead for CB requires 11.840\% under both controls. Yet 1 MWh is small relative to the roughly 1,120 MWh of expected weekly shortfall on the existing grid. With the reports held exactly fixed, CB cannot win by 1\% of that shortfall on this library.\note{Figure 1 and Table 10 use the six 2025 rows of B22.25, bounds.json, at targets 0 and 1. The first tie and strict improvement have different attainment conditions, as Section 8.3 explains.}

The word \emph{exactly} matters. An estimated histogram may be close to its target even when the distributions of individual histories differ. We therefore vary the accuracy of the reports separately from the probability assigned to new combinations. This exposes a second way the conclusion can fail. A small error in a report can make a large lead possible even under a tight limit on total probability movement.

Neither calculation tells us how often a population of generators would produce such a lead. To address that question we draw outages from specified processes, account for uncertainty in the comparison, and repeat the decisions on fresh draws. The distinction between what the report permits and what the sampling evidence supports governs when we abstain.

\major{Related work}{Identification, dependence and investment choice}

The question belongs to partial identification. As in Manski (2022), what would follow from knowing a distribution of observables exactly must be distinguished from what can be inferred from a sample. We report the range consistent with information and allow abstention. We do not minimize regret over a set of actions. Moment bounds via convex optimization (Bertsimas \& Popescu, 2005), correlation robustness with known marginals (Agrawal et al., 2009) and two-stage optimization with marginal constraints (Neufeld \& Xiang, 2022) supply closely related frameworks. Here we evaluate both projects under the same law. Subtracting separately optimized project losses could compare two different laws.

The RTS-GMLC data provide a common network for reliability comparisons (Grid Modernization Laboratory Consortium, source revision below). Empirical work by Murphy, Sowell and Apt (2019) documents the importance of time-varying failure and recovery probabilities. Murphy, Lavin and Apt (2020) study the implications of temperature dependence for resource adequacy. Our calendar matching does not ensure temperature-dependent failures. Wang et al. (2022) develop transmission expansion planning under uncertainty about equipment outages and contingency probabilities. Our question starts with two fixed alternatives and asks which reports resolve their ordering.

Chronological clustering and representative periods address the computational cost of retaining temporal variability in expansion planning (García-Cerezo et al., 2021, 2022). Here dispatch still spans all hours. The planner observes a compressed description of outages. This places the question close to optimization with overlapping marginals (Doan et al., 2013). There is also a connection with contingency tables. Sparse marginal releases can restrict the underlying records sharply (Dobra et al., 2003). A report can appear useful because of which histories happen to be present. Sections 7.5–7.8 examine this possibility.

The distinction becomes concrete when the observations are pairs of complete paths. Matching all pairs leaves a problem of arranging triples, and the attainable loss may depend on arrangements that no single permutation can produce.

Optimization with several prescribed projections is a multistochastic transport problem (Gladkov, Kolesnikov, \& Zimin, 2018, 2020). A binary construction using bitwise addition has a direct precedent there. Latin squares give vertices of a three-dimensional stochastic array, and fractional vertices must also be considered (Linial \& Luria, 2012). The linear bounds and decomposition below specialize established arguments. We claim neither a new class of probability distributions nor a new transport theorem. The empirical question is how much these distinctions matter after chronology, network limits and storage dispatch enter the loss calculation.

Swapping observations to preserve marginal counts has a long history. Dobra (2003) proves connectivity results under decomposability. Here the swaps generate candidates and need not connect the feasible set with its additional baseline equalities. The search also relates to high-dimensional transport methods that generate new columns from old ones (Friesecke et al., 2021). We preselect candidates without the new losses. Passing a finite test does not bound the largest violation over an unsearched set.

Minimizing variation distance under linear restrictions is established mathematics (Charalambous et al., 2013). The critical radius is related to the breakdown frontiers of Masten and Poirier (2019), who study how conclusions change as assumptions weaken. Here the distribution moves on a fixed finite set and we do not estimate a statistical frontier. Qiu et al. (2023) already use variation constraints on representative-day probabilities in integrated generation, transmission and storage planning. Our application asks for the smallest redistribution that changes a comparison of two fixed projects while retaining the same reported histories and operating baselines.

The contribution examined here is a controlled comparison of reports, supports and decision margins on one dispatch benchmark. The examples do not establish priority for a general method or resolve the independent question of mathematical novelty.

\major{Network model}{The network, storage and outage process}

To decide whether two outage distributions agree, we need to specify what a planner observes. To decide whether that agreement matters, we also need a score for each possible history. We construct the scores first so that subsequent changes in probability cannot change how the grid operates in any one history.

\minor{Two upratings on the same network}

We use the 73-bus, 120-branch RTS-GMLC benchmark with 73 modeled thermal generators in three areas. Line CA-1 connects buses 325 and 121. CB-1 connects 318 and 223. Their continuous limits start at 500 MW. The principal comparison increases CA-1 by 100 MW or CB-1 by 75 MW. Earlier chronology experiments used 100 MW on both lines. We distinguish those results throughout.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\begingroup\centering\noindent
\begin{tikzpicture}[font=\small\sffamily]
\node[draw=ocean,fill=wash,minimum width=3cm,minimum height=.95cm] (C) at (0,2.5) {Area C\quad 313};
\node[draw=ocean,minimum width=2.8cm,minimum height=.95cm] (A) at (-3.8,0) {Area A\quad 121};
\node[draw=ocean,minimum width=2.8cm,minimum height=.95cm] (B) at (3.8,0) {Area B\quad 223};
\draw[very thick,ocean] (C) -- node[above left,align=center]{CA-1\\325 to 121} (A);
\draw[very thick,clay] (C) -- node[above right,align=center]{CB-1\\318 to 223} (B);
\node[below] at (A.south) {500 to 600 MW};
\node[below] at (B.south) {500 to 575 MW};
\end{tikzpicture}
\par\endgroup
\captext{Figure 2. Rating changes considered separately. Bus 313 hosts storage. Only the two candidate branches are shown. Actual DC flows can have either sign.}
\end{figure}

For policy \(p\) and outage history \(x\) write \(B_p(x)\) for existing-grid loss and \(G_p(x)=L^{CA}_p(x)-L^{CB}_p(x)\). Negative values favor CA. We reverse earlier source-table signs where needed. A margin for a distribution \(Q\) is \(m_p(Q)=\max\{1\ {\rm MWh},0.01\,E_Q B_p\}\). The margin is illustrative. We use it in the final experiments and identify earlier strict-sign tests separately.

We evaluate the existing grid and each upgrade on identical hours, failed units and initial storage. Computing all six losses before assigning probabilities keeps the comparison paired. If a history receives twice as much weight, its contribution doubles for each network and each policy.\note{RTS-GMLC branch.csv, rows keyed by CA-1 and CB-1. See Appendix C for the independent branch readback.}

\minor{Storage dispatch with and without foresight}

For hour \(t\), let \(d_t\) denote bus demand, \(g_t\) dispatched generation, \(\bar g_t\) available supply, \(s_t\) shed load, \(f_t\) branch flow and \(\theta_t\) bus angles. With incidence \(A\) oriented to measure net export, fixed DC flow map \(F\) and design limits \(r^j\), the constraints are

\[
\begin{aligned}
f_t&=F\theta_t, & |f_t|&\le r^j,\\
A^\top f_t&=g_t-d_t+s_t+e_{313}(v_t-u_t),&
0\le g_t&\le\bar g_t,\quad 0\le s_t\le d_t .
\end{aligned}
\]

One reference angle is fixed. Storage at bus 313 charges at \(u_t\) and discharges at \(v_t\), both in MW. For one-hour steps and \(\eta=\sqrt{0.85}\),

\[
\begin{aligned}
E_{t+1}&=E_t+\eta u_t-v_t/\eta, & E_0&=75,\qquad 0\le E_t\le150,\\
0&\le u_t,v_t\le50, &u_tv_t&=0 .
\end{aligned}
\]

Energy is in MWh. The restriction \(u_tv_t=0\) is nonconvex. A binary charge-direction formulation can enforce it when a relaxed schedule fails the check (Appendix A). There is no terminal target. Weekly foresight minimizes the sum of load shed over the 168 hours. The causal policy minimizes current shedding, then favors charging by minimizing net discharge within a small served-load tolerance. These operations omit commitment, reserves, ramping, AC voltage limits and endogenous line outages. The two policies test different information assumptions, with no guarantee that either reproduces actual dispatch.

Sum shed MW over buses and multiply by the one-hour interval before summing over time. The same unit, MWh per week, is used for the expectation of this loss. Storage can make the hour of a shortfall consequential even when total weekly available energy agrees. The vector \(e_{313}\) injects storage output only at its connection bus.\note{B22.20 dispatch specification and B22.23 expansion. Numerical recovery and limits of the checks in Appendix A.}

\minor{Matched calendars and generator transitions}

The original chronology stress test uses a fixed benchmark week of July 24–30, 2020. Later tests combine EIA-930 hourly demand and hydro with ERA5 wind and shortwave inputs accessed through Open-Meteo. Hour ending in UTC is shifted by nine hours to hour beginning at fixed UTC\ensuremath{-}8. Demand in AZPS, NEVP and CISO supplies the three area profiles. Hydro uses SRP, NEVP and CISO. The mapping averages 2021–22 scaling gains, caps area demand at 2,850 MW, allocates demand by bus shares and limits hydro by nameplate. Weather inputs use 21 site keys. These synthetic injections reproduce selected time profiles on the benchmark network.

The 2021–23 August weeks include pumped storage in hydro. The 2024–25 August weeks exclude it. Comparisons within a panel share inputs. Cross-campaign differences cannot be attributed to one change in the outage model. The separate 2020 calendar exercise used complete late-summer weeks because of missing hydro data. The 2025 gap lay outside the selected August 8–14 window. Repeated dates and fitted scaling preclude a claim of independent full-weather-year validation.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Which weeks enter the main comparison?}

\tabstart\begin{tabular}{@{}lll@{}}\toprule
Calendar & Input convention & Use\\\midrule
August 8–14, 2021–23 & Hydro with pumping & Unit histories\\
August 8–14, 2024–25 & Pumping excluded & Area and pair reports\\
July 10–16, 2024–25 & Pumping excluded & Additional panels\\\bottomrule
\end{tabular}\tabend
\end{table}

The raw adjusted CISO hydro series in the 2020 summer screen lacked 2,026 of 2,928 hours. SRP lacked one hour in 2025. Restricting that screen to complete weeks changes the season represented by 2020. The benchmark week used for early reordering experiments is distinct from this later weather exercise.\note{EIA Form EIA-930 and Open-Meteo ERA5. The August dates follow B22.20 windows.json and its replay record. A B22.23 evidence note incorrectly lists August 1–7. No arrays were shifted.}

For generator \(g\), the initial down probability is its forced outage rate. Per-hour onset and return probabilities are reciprocals of mean time to failure and repair in hours. When the rate parameters are consistent, this initialization is stationary for a single unit. Separate innovation streams govern onset and persistence in the principal dependence experiments. Sharing one uniform draw across units within an area changes their co-occurrence while retaining each marginal threshold. A 75\% selector means that an area uses a shared draw with probability 0.75. It does not imply 75\% outage probability. The selector settings are stress assumptions. Daily reactor output cannot calibrate hourly forced outages without event causes and time at risk.

For a fixed-rate unit write \(\alpha=1/\mathrm{MTTF}\) and \(\beta=1/\mathrm{MTTR}\). In the order available, down, its hourly transition matrix and stationary down probability are

\[
P=\begin{pmatrix}1-\alpha&\alpha\\ \beta&1-\beta\end{pmatrix},
\qquad \pi_{\rm down}=\frac{\alpha}{\alpha+\beta}.
\]

The stationary expression follows by equating the flows into and out of the down state. It describes a single chain. If two available units use one uniform variate, their joint probability of failing on that step is the smaller onset probability. With independent draws it is the product. The individual probabilities are the same in both constructions.

A generator path is its complete binary record. An area path retains the simultaneous records of all its units. Reassigning whole area paths preserves within-area chronology, including coincident failures. Reassigning individual paths can change it. The two operations therefore support different claims.\note{Illustrative two-state calculation. The conditional sharing regimes and their coupling are specified in Section 7.1.}

\major{Identification}{What the reports determine}

For each history we now have six losses, one for each combination of network and operating policy. The remaining uncertainty concerns their weights. We begin with the decision for a fixed report and then consider the uncertainty that arises when the report itself comes from a sample.

\minor{Bounds for a fixed report}

Fix the dispatch table before optimizing over probabilities. A report consists of expectations of functions on the scenario set, including indicator functions for reported categories. Let \(q\ge0\) be a probability vector. Stack its normalization and all reported equalities as \(Mq=b\). If bounds are needed, write them as \(Nq\le d\). Assume the feasible set \(\mathcal Q\) is nonempty. For a loss contrast vector \(g\), define

\[
\ell=\min_{q\in\mathcal Q}g^\top q,\qquad
h=\max_{q\in\mathcal Q}g^\top q .
\]

\kw{Sign test and weak duality.} A strict CA ordering holds throughout the set exactly when \(h<0\). Both strict orderings are possible exactly when \(\ell<0<h\). If \(M^\top a+N^\top c\ge g\) and \(c\ge0\), then \(a^\top b+c^\top d\) bounds \(h\) above. A feasible distribution attaining that number establishes sharpness.

\kw{Proof.} The feasible set is a closed subset of the probability simplex, so extrema exist. The signs follow by attainment. Multiply the componentwise inequality by the nonnegative probability vector and insert the constraints. Equality between a feasible score and the upper bound leaves no room for a larger score. Apply the same argument to the negative score for a lower bound. A zero endpoint allows a tie. \(\square\)

If \(h<0\), every permitted redistribution leaves CA ahead. If \(\ell>0\), every one leaves CB ahead. If \(\ell=0<h\), CB is weakly preferred throughout, with at least one tie. A wide interval wholly on one side can settle the ranking more decisively than a narrow interval straddling zero.

Adding constraints without changing their targets can only shrink this range, provided the new set is nonempty. Adding admissible scenarios while allowing zero weights on them has the opposite effect. These two operations account for the changes in Tables 6 and 9.

A bound on one score settles the choice for one operating policy. The investment, however, must be chosen before the planner knows which operating assumption will prove more informative. The relevant adverse distribution must therefore work for both policies at once.

To test material reversals let \(s=+1\) target CB and \(s=-1\) target CA. Solve once per direction,

\[
\begin{aligned}T_s&=\max_{q\in\mathcal Q,\,t\in\mathbb R}t,\\
t&\le sG_p^\top q-1,\quad t\le(sG_p-0.01B_p)^\top q
\\ &\hspace{25mm}\text{for each policy }p.\end{aligned}
\]

The smaller of the two right sides is exactly the excess over the larger required margin. Thus both \(T_+>0\) and \(T_->0\) are necessary and sufficient for opposite material decisions, each supported by a law common to both policies. At zero optimum at least one margin binds and no strict common decision in that direction is feasible. Strict signs alone use a zero margin. This LP operates on already computed losses, independent of whether the dispatch model is convex.

For a strict CA decision with both margins we maximize \(G_p+1\) and \(G_p+0.01B_p\) in expectation separately for each policy and require every upper bound to be negative. For a reversal under both policies, one common law must support each direction. Separate extrema for different policies need not furnish such a witness.

Suppose the feasible gap vectors are the segment joining \((2,-3)\) and \((-3,2)\) MWh. Each policy can attain \(+2\) MWh. Every common law has a sum of \(-1\) MWh across the two coordinates. At least one coordinate must therefore be negative. The best smaller gap is \(-0.5\) at the midpoint. Quoting only the separate maxima would suggest a simultaneous reversal that is impossible.

Conversely a single common feasible law above both cutoffs proves possibility, even if its score is well below the optimum for either policy.

\minor{What pairwise information leaves undetermined}

Suppose \(X,Y,Z\) are finite nonempty sets of complete area paths. A pair report specifies the three probability tables on \(X\times Y\), \(X\times Z\) and \(Y\times Z\). Fix anchors \(x,y,z\). Define

\[
\begin{aligned}
Df(a,b,c)={}&f(a,b,c)-f(x,b,c)-f(a,y,c)-f(a,b,z)\\
&+f(x,y,c)+f(x,b,z)+f(a,y,z)-f(x,y,z).
\end{aligned}
\]

\kw{Dense-product value identity.} Let the only constraints be the prescribed pair distributions on the full product. Suppose at least one feasible law assigns positive probability to every cell. For a real-valued score \(f\), the following statements are equivalent.

\begin{enumerate}\setlength{\itemsep}{1pt}\item All feasible laws give the same expectation of \(f\).

\item The anchored contrast vanishes for every \(a,b,c\).

\item There are functions \(u,v,w\) with \(f(a,b,c)=u(a,b)+v(a,c)+w(b,c)\).\end{enumerate}

\kw{Proof.} If a contrast is nonzero, its eight signed cells have zero sum on every pair projection. The positive law permits a small perturbation in either direction without any negative cell. The expectations differ. Thus 1 implies 2. Rearrange the zero-contrast equality and set

\[
\begin{aligned}
u(a,b)&=f(a,b,z)-f(x,b,z)-f(a,y,z)+f(x,y,z),\\
v(a,c)&=f(a,y,c)-f(x,y,c),\qquad w(b,c)=f(x,b,c).
\end{aligned}
\]

This gives 3. The pair reports integrate these three terms separately, proving 1. \(\square\)

The construction uses the slices through one fixed triple. If any coordinate coincides with its anchor, the alternating terms cancel in pairs. Thus a nonzero contrast always supplies eight distinct cells for the perturbation. Different anchors can give different decompositions with the same score.

It would be too demanding to insist that the report determine the exact expected loss difference whenever it determines a choice.

The identity concerns expected value. For a simple example take three binary variables with uniform pair distributions. The laws uniform on even and odd parity agree on every pair. A score equal to \(1+{\bf1}_{111}\) has expectations 1 and 1.25. The sign is fixed although the value changes. If instead the score is \({\bf1}_{111}-1/8\), the expectations have opposite signs. Positivity matters to the perturbation argument. If all three pair reports force a single joint atom, a function's values on the excluded cells cannot be tested.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Exhibit 1. A report with two different completions}

\tabstart\begin{tabular}{@{}lcc@{}}\toprule
& Even law & Odd law\\\midrule
Cells with mass \(1/4\) each & 000, 011, 101, 110 & 001, 010, 100, 111\\
Mass of each pair outcome & \(1/4\) & \(1/4\)\\
Mass at 111 & 0 & \(1/4\)\\
First score & 1 & \(5/4\)\\
Second score & \(-1/8\) & \(+1/8\)\\\bottomrule
\end{tabular}\tabend
\end{table}

The equally weighted mixture is positive on all eight cells. For any law with these pair reports, the event 111 is contained in the event that the first two bits are both one. Its probability is therefore at most \(1/4\). Nonnegativity gives the other bound. The displayed laws attain both, so the second score ranges over the entire interval \([-1/8,1/8]\).

No dispatch model is needed for this example. Its purpose is to show what a value theorem can establish before a network score is supplied. For the actual grid the score must be evaluated, and the feasible perturbations may be much more restricted.

The example uses every possible combination of the three binary variables. Empirical libraries rarely contain every combination of the underlying histories. On such a library the correct test depends on which cells can actually carry probability.

\kw{Sparse-support version.} For equality reports including normalization, let \(S\) consist of cells positive under at least one feasible law. The value is identified precisely when \(f_S\) is in the row space of \(M_S\), the matrix restricted to these columns. Indeed, average one feasible witness per active cell to obtain a law positive on \(S\). Any vector in the null space of \(M_S\) can be added and subtracted at sufficiently small scale. Thus an invariant score annihilates this null space and belongs to the row space. Conversely a row combination integrates to a known linear combination of report entries. For pair indicators this is a pair sum on active cells. This elementary linear algebra also allows baseline rows. It does not require the score to be representable on excluded triples.

Appendix B.2 gives a machine-checked proof of this real-valued criterion on the active set. The empirical support of complete paths is sparse. The dense argument applies to the regime labels under the product law. Applying it directly to all combinations of empirical area paths would be invalid. We therefore enumerate feasible triples and certify bounds directly. The theorem alone cannot establish the empirical sign.

Consider the even law alone as the scenario library in Exhibit 1. Every permitted law assigns zero to 111, so the second score is fixed at \(-1/8\). Append the odd cells with reference weight zero and keep the same pair reports. The odd law is now admissible and attains \(+1/8\).

The reference distribution has not moved. What changed is the collection of competing distributions. A certificate established only on the four old cells makes no assertion about the prices of the other four. Section 8.1 tests this failure mode with unchanged empirical targets.\note{The integer analogue is Support22.kernelCriterion. The real-valued row-space statement above is a mathematical argument outside that formalization.}

\minor{Sampling uncertainty and abstention}

The finite interval conditions on the empirical reports. Sampling error arises because a fresh panel can supply different reports. For the final prospective comparison each panel contains 512 independent blocks. Within each block the 27 outcomes reuse innovations. We form block averages, then estimate the standard error from variation across blocks. For \(n=512\) the two-sided interval for a contrast has half-width \(t_{511,1-0.025/300}\hat\sigma/\sqrt{512}\). The divisor 300 was fixed before the run and covers 136 computed intervals. This Student approximation can be unreliable in sparse tails.

For mirror laws L and R set \(D=B_L-B_R\) and \(H=(B_L+B_R)/2\) using within-block means. Baseline equivalence requires the upper interval endpoint for \(D-0.01H\) below zero and the lower endpoint for \(D+0.01H\) above zero. A CB decision requires lower bounds above 1 MWh on the gap and above zero on the gap less 1\% of baseline. A CA decision requires the gap upper endpoint below \(-1\) and the upper endpoint for gap plus 1\% of baseline below zero. A replicated reversal needs both policies, both panels in the year and the same opposite directions across the two laws. Otherwise we withhold the reversal claim. These intervals address prespecified laws. They are not confidence intervals for the optimized endpoints.

For a prespecified law, let \(Z_b\) be its weighted contrast in block \(b\). The sample variance uses \(\sum_b(Z_b-\bar Z)^2/(n-1)\). Replacing \(n\) by \(27n\) while ignoring the dependence would count the same innovations repeatedly. In a paired comparison, take the difference inside each block before estimating this variance. If the shared shocks cancel, the contrast can be precise even when both levels are uncertain.\note{B22.20 protocol and inference. Post hoc deletion and sensitivity analyses are presented separately in Section 7.4 and Appendix B.}

\major{Chronology}{From a single observation to a weekly history}

The preceding bounds can test any specified report. Choosing what to report is harder. The first experiments illustrate why a measurement that appears decisive on the histories used to select it can fail on a second draw. They also explain why later experiments preserve entire area histories.

\minor{Why the selected hour failed to transfer}

We began by asking a planner to choose between two 100 MW increases under weekly foresight. Each of 512 histories has the same weight. We can reorder events within a history as long as its endpoints, the counts of complete thermal states at each clock hour and the counts of the 167 directed transitions remain unchanged. In a stricter variant we also preserve the clock hour at each departure. The planner sees baseline EUE and selected outage measurements.

On the calibration sample we examined 504 possible measurements. Knowing the mean unavailable capacity in Area 1 at hour 41, counting from zero, was enough to keep CB ahead. The first tie required a change of 0.727771 MW. To find out whether we had learned something about that hour or merely about the sample, we fixed the hour before drawing further histories. On 97 of the next 104 panels, the choice was already clear without the measurement. On the other seven, both rankings remained possible even when the observed mean and baseline were exact. We extended collection twice after finding no initial counterexample, so the fraction seven out of 104 cannot estimate how common the ambiguity is.

Panel H61 shows how the measurement fails. We changed three of its 512 histories, using the full conditional mass of two substitutions and approximately 0.973873 of the third. The entire second day remained unchanged. The mean at the selected hour stayed at 150.95703125 MW, and baseline EUE stayed at 1,082.142182 MWh. Yet CA's 1.692960 MWh advantage became a 0.860954 MWh advantage for CB. The sign changed, although the second lead fell short of the 1 MWh margin used later.

Even a perfectly accurate instrument would have returned the same reading in both cases. The calibration distance of 0.727771 MW thus measures how far a mean could move on the original sample. It gives neither a probability budget nor an accuracy specification that would protect the choice on H61.\note{B22.6–8, frozen hour 41 and H61. The original source convention for the benefit of CA is reversed here. The matched mean and existing-network loss retain their original units.}

Because preserving a day did not resolve the ambiguity, we considered what the planner would gain from observing several days. The answer depends on what a measurement records. Recording means on several days and recording which observations belonged to the same week impose different restrictions.

For the seven selected panels, the unique minimum schedule among reports of full daily profiles of area-hour means was days 1–4. Each day costs 72 scalar means. In another menu, a joint frequency table of three linked area-hour observations sufficed, while all 126,756 pairs of columns failed somewhere. A histogram of triples can encode many probabilities. Three columns and three means carry different information. The minimum depends on the report menu and on whether we ask for one schedule across all panels. On a further 64 panels the sign was already determined without additional reports. None therefore tested the incremental benefit of the selected schedule.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Two different measurement budgets}

\tabstart\begin{tabular}{@{}ll@{}}\toprule
Allowed report & What the experiment establishes\\\midrule
Daily means by area and hour & Four days, \(4\times3\times24=288\) means\\
Two linked columns & No universal pair among \(\binom{504}{2}\)\\
Three linked columns & At least one joint table suffices\\\bottomrule
\end{tabular}\tabend
\end{table}

One way to separate the budgets is to consider two hours with binary outages. Independent outages and perfectly synchronized outages can have the same two means. Their joint frequencies differ. Adding a third column to a linked table refines every existing cell, whereas adding a mean contributes just one scalar equation.

A minimum found on counterexamples selected for difficulty need not minimize collection costs on future panels. Conversely, a fresh panel already resolved by the baseline cannot distinguish a useful schedule from an irrelevant one. A prospective comparison needs to report how often its starting report was ambiguous.\note{B22.8–9. A report is judged by whether the same schedule works on every selected panel. No claim of minimum storage in bytes is implied.}

\minor{How strongly can the future depend on the past?}

Replacing realized suffixes creates a different decision problem. A donor may be used repeatedly unless the model preserves donor probabilities. Preserving those probabilities removed a reversal on a sparse graph of permissible exchanges. A subsequent design crossed observed prefixes with independent future innovation sequences. This separates ambiguity about their association from a change in marginal probabilities. Two initial product-library panels retained CB under the specified restrictions. A later screen deliberately sought closer alternatives and selected the 100/75 MW pair. Only one of four evaluation panels put both reference gaps within 15 MWh of zero.

For 128 equally weighted prefixes of 138 hours and 64 equally frequent future tapes, let \(q(j\mid i)\) be the conditional tape distribution. Require the tape marginal to remain uniform, preserve weekly foresight baseline EUE at the product value and bound \(64q(j\mid i)\le K\). At \(K=1\) independence is forced. Over the four reference panels, the first tie against each panel's own product winner occurred in H4 under weekly foresight in the numerical bracket \(5.1649216829\le K_*\le5.1649217731\). A strict guarantee requires staying below contact. This is a threshold in one nested family. It does not identify a preferred project across samples.

A uniform conditional row sums to one with all entries \(1/64\). At \(K=1\), the cap and that sum force every entry to equal the cap. At \(K=64\), the cap itself is vacuous, although the tape marginal and baseline remain binding. Between the two, increasing \(K\) nests the feasible sets. The first tie is meaningful in this family even if the sign of the product law changes in a new panel.\note{B22.9–12. The H4 bracket uses a prefix and tape contingency table. The distance in Section 8.3 uses a different support, reference law and metric.}

The instability of the reference itself became apparent when we used an independent 10,240-week comparison to select CB. Its estimated advantages were 9.055 MWh under foresight and 9.905 MWh under causal operation. We then tested that choice on two larger prefix panels. Even at independence both estimates favored CA under foresight. The weekly gaps were \ensuremath{-}24.755 and \ensuremath{-}38.228 MWh. Standard errors were 4.710 and 4.609 MWh for the original two policies, versus 19.923 and 23.403 MWh for the two fresh weekly estimates. Shared prefixes and tapes induce dependence. Adding variance contributions from row and column means can count interaction variation twice. Neither fresh estimate lies two such standard errors from zero.

Reconstructing innovations and transitions separately and checking line increments recovered all four signs. The checks weaken a coding explanation without identifying the cause of the disagreement. In a retrospective comparison, weighting the two fresh weekly means by inverse squared crossed standard errors gives \ensuremath{-}30.416 MWh. Assuming independent panels and reference, the difference from +9.055 MWh is 2.485 combined standard errors, using \(\sqrt{4.710^2+(19.923^{-2}+23.403^{-2})^{-1}}\) with unrounded inputs. This discrepancy merits investigation. The weighting is post hoc and the standard errors are estimates. A zero perturbation sufficed to defeat the proposed choice because the new reference already disagreed. No ambiguity within a single panel is needed to explain that failure.

\minor{Variation across calendars}

For the September 2024 peak week a weekly foresight advantage of 36.51 MWh for CA fell to 16.48 on 4,096 fresh histories with fixed rates. The heat-sensitive analysis gave 18.86 MWh on the paired draws. The calendar held constant while sampling and then the outage model changed. In a separate six-window forecast exercise spanning late summer 2020 and summer 2025, an area-based rule and always choosing CA each obtained two confirmations and four unresolved outcomes. A retrospective measurement distinguishing known rows is weak evidence of forecast skill.\note{B22.11–16. The fixed-rate and heat-sensitive estimates are paired on the later draws. The retrospective weighted comparison does not define a prospectively calibrated test.}

\major{Area dependence}{When failures coincide across areas}

The chronology tests varied the order of events within a week. We now preserve the sequence of failures and recoveries for each generator and vary the identities of the other generators that fail in the same week. This separates the effect of persistence from the effect of coincidence.

\minor{Matching complete unit histories}

For each August 8–14 calendar in 2021–23, two panels each contain 128 independent groups of eight weekly histories. In each group one configuration retains area A's common shocks and reassigns B generator paths by cyclic shifts. The other exchanges A and B. C is retained. The within-area common selector probabilities were 0.75, 0.75 and 0.50 respectively. Every unit retains its eight complete trajectories with their multiplicities. Every change applies identically to the existing grid and both upgrades.

We then let the probability of the first configuration vary from 0.25 to 0.75 in each group. At the equal blend we measure the two policy-specific baselines. We constrain both expectations to these same values. For direction \(s\in\{-1,1\}\), maximize the smaller of \(sE_QG_p-m_p(Q)\) across policies. Each direction can choose its own group weights. A positive optimum in each direction demonstrates opposite material choices on the same report.

Both directions were feasible in all six panels with the two baseline constraints. Also fixing each of A and B's outage variances averaged over 168 hours reduced the count to three. In an exploratory extension we also fixed the two areas’ separate raw fourth moments pooled over hours and paths and empirical distribution function immediately below and at its reference 95th percentile. Three panels still allowed both choices, including both 2023 panels.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 1. Matched reports, 2023, MWh per week.}
\hint{The last two columns give optimized excess above the policy-specific margins, taking the worse policy in each direction.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{Foresight baseline} & \textbf{Causal baseline} & \textbf{CA excess} & \textbf{CB excess}\\\midrule

2023a & 244.919 & 245.764 & 5.767 & 8.466\\

2023b & 243.314 & 244.107 & 2.090 & 8.081\\

\bottomrule\end{tabular}\tabend
\end{table}

Equality holds on rounded micro-MWh losses and the stored capacity statistics. The optimizer sees outcomes. A fitted rule failed to transfer the joint result between panels in all three years. The table establishes compatibility of the reports with both decisions. It supplies no frequency for either law in service.\note{B22.17, tail table, data rows 9–12.}

\minor{Reassigning the histories of entire areas}

Can a rule specified before the outages are drawn also change the ranking? For August 8–14 in 2024 and 2025, each panel contains 256 independent groups of four input tapes. Assign A tape \(i\), B tape \(i+1\), and C tape \(i\) or \(i+1\) modulo four. This preserves each area's multiset of complete joint paths, and A and B stay fixed row by row. The two routes synchronize A with C or B with C. They change cross-area dependence. Two other offsets supply controls.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 2. Prespecified routing with a 75\% common selector, gaps in MWh. Positive favors CB and negative favors CA.}

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{AC foresight} & \textbf{AC causal} & \textbf{BC foresight} & \textbf{BC causal}\\\midrule

2025a & 143.75 & 145.19 & \ensuremath{-}138.96 & \ensuremath{-}136.55\\

2025b & 134.85 & 136.40 & \ensuremath{-}146.75 & \ensuremath{-}144.52\\

\bottomrule\end{tabular}\tabend
\end{table}

Both 2025 panels cleared the margin tests in opposite directions under the two routes. Only one 2024 panel did. At 25\% neither year replicated a reversal under the decision rule. The baseline equivalence tests failed to establish agreement even at 5\%. In 2025a the two independent-offset controls differed by \ensuremath{-}15.75 and \ensuremath{-}15.40 MWh. Both diagnostic mean intervals excluded zero. The anomaly did not recur in 2025b. The smallest of 64 fixed-position signed-rank probabilities was 0.0346 and did not clear the adjusted threshold. These diagnostics test different hypotheses and cannot resolve the warning.\note{B22.18, calls table, data rows 17–18 and 25–26.}

A routing rule involves no fitted group weights. Its loss contrasts are therefore suitable for the specified sampling check. But a route can change the existing-grid losses. Without evidence of their equivalence the experiment shows the effect of coupling alone only conditional on the input inventories. It cannot replace the matched comparison in Table 1.

A more difficult objection arose from the two control routes. Neither was designed to favor one importing area, so an unexplained difference between them would weaken the geographic interpretation.

We regenerated the routed hourly area totals from the random streams in all 1,024 groups. All matched. For one fixed position within a group, the two unused tapes assigned to C under the independent offsets are exchangeable given A and B. Swapping them negates the paired difference. We therefore flipped signs independently across groups and compared absolute mean differences using 100,000 random assignments per test and a plus-one correction. This argument need not hold jointly across the four positions, which reuse tapes. Of 64 position-specific tests, the minimum Monte Carlo probability was 0.00717, above \(0.05/64\). For the anomalous panel it was 0.02516. These exploratory checks address routing errors and isolated positions.

To check dispatch order we isolated the two 75\% controls for 2025a, reversed their order and recomputed 2,048 weekly scenarios. Across 12,288 design and policy losses the largest absolute discrepancy was below \(3.96\times10^{-6}\) MWh. The two differences remained \ensuremath{-}15.747 and \ensuremath{-}15.402 MWh. This weakens an order-effect explanation. Common implementation errors and the calibration of the pooled mean test remain unresolved. The historical bootstrap checks had few observations in the adjusted tails. We therefore treat this as a mechanism demonstration. Signed cross-area covariance distinguished these routes. No general sufficiency result for covariance follows.

Table 1 supplies matched baselines with fitted weights. Table 2 supplies a rule fixed in advance with unresolved baseline equivalence. Combining the favorable features of the two tables into a single claim would misstate the evidence.

The synchronized routes deliberately change which area pairs share risk. To isolate dependence left after all pair information is held fixed, the next construction preserves every pair projection before looking at the dispatch results. It also keeps the simpler fixed-law comparison separate from searches over fitted laws.\note{B22.18 and B22.19. The failure to explain the offset anomaly remains part of the evidence. The independent-offset routes serve as controls for the coupling mechanism.}

\major{Pair reports}{How much dependence do pair reports capture?}

If two areas can change partners freely, a reversal may reflect an ordinary change in their pairwise dependence. We remove that explanation by requiring all three pairs to agree. The binary example in Section 4.2 shows why three-way dependence may still vary. Whether it affects the line ranking depends on the network losses.

\minor{Holding every pair fixed within a block}

A binary control coupled shared innovations by a bitwise exclusive-or operation with or without a leading-bit flip. Crossing the two variants of each area produces four even and four odd assignments per block. Every two-area path report agrees. In 16 panel, intensity and policy comparisons, neither the two fixed choices nor retrospective block-specific choices reversed the sign. At the high setting the two replicates in each year disagreed about the point winner. The largest fixed-law difference was 0.83 MWh. A small average can hide material changes in a few blocks.

The principal three-regime experiment uses independent area innovations and selects the within-area sharing probability for the entire week from 25\%, 50\% and 75\%, labeled 0, 1 and 2. Let \(i,j,k\) denote the choices in areas A, B and C. Draw \(i,j\) uniformly and independently. Law L uses \(k=i-j\), R uses \(k=j-i\), and S uses \(k=-i-j\), all modulo three. P averages all 27 combinations. At \(i=2,j=0\) the mirrors give \(k=2\) and \(k=1\) respectively. Each map permutes the third coordinate when either input is fixed. Every pair of labels occurs exactly once among nine outcomes. Each area's path depends only on its label and local innovations. Consequently the entire empirical pair reports agree, even with repeated paths.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Exhibit 2. Which label goes to area C?}

\[
L=\begin{pmatrix}0&2&1\\1&0&2\\2&1&0\end{pmatrix}\qquad
R=\begin{pmatrix}0&1&2\\2&0&1\\1&2&0\end{pmatrix}\qquad
S=\begin{pmatrix}0&2&1\\2&1&0\\1&0&2\end{pmatrix}.
\]
\end{figure}

Rows correspond to A and columns to B in increasing order. All three matrices use each symbol once per row and column. Their lower right entries show why only S includes the triple-high cell.\note{B22.19 binary experiment and B22.20 three-regime design. The product P assigns probability 1/27 to each labeled triple before averaging over blocks.}

For each of two previously examined August calendars we generated two fresh panels of 512 independent blocks. Enumerating 27 combinations per block gave 55,296 week evaluations. We checked the first 64 blocks per panel before scaling and retained them without tuning. The alternative S includes the triple-high cell absent from L and R. It is a descriptive control.

A change of label need not change stress. Let \(a,b,c\) be offline GW at an hour. We examined the mean of \((a-b)abc\) and a signed count of hours with C and A at least 500 MW offline and B below 200 MW, less the count exchanging A and B. The mirror laws changed that signed count in only 6, 2, 1 and 3 blocks of the respective panels. All adjusted intervals for both diagnostics included zero. The experiment has little leverage on rare simultaneous stress.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Figure 3. Blocks with a change in the signed hour count}

\begingroup\centering\noindent\begin{tikzpicture}[x=1cm,y=.65cm,font=\small\sffamily]

\fill[ocean] (0,0.0) rectangle (7.0,0.56);\node[right] at (7.0,0.27) {6 of 512};

\node[left] at (0,0.27) {2024a};

\fill[ocean] (0,-1.42) rectangle (2.3333333333333335,-0.8599999999999999);\node[right] at (2.3333333333333335,-1.15) {2 of 512};

\node[left] at (0,-1.15) {2024b};

\fill[ocean] (0,-2.84) rectangle (1.1666666666666667,-2.28);\node[right] at (1.1666666666666667,-2.57) {1 of 512};

\node[left] at (0,-2.57) {2025a};

\fill[ocean] (0,-4.26) rectangle (3.5,-3.6999999999999997);\node[right] at (3.5,-3.9899999999999998) {3 of 512};

\node[left] at (0,-3.9899999999999998) {2025b};

\end{tikzpicture}\par\endgroup
\end{figure}

The count compares two different configurations of simultaneous outages. A zero change can mean that neither configuration occurred or that the differences canceled. An unchanged diagnostic therefore does not establish equality of the physical paths. The small number of affected blocks also explains why a change of assignment rule can be a weak test of the limits of the report.\note{B22.20, exposure diagnostics. The plotted quantity counts blocks, not hours or significant effects.}

\minor{Optimizing over all admissible assignments}

Retaining block labels, multiply each admissible regime probability cube by nine. Each line sums to one. We enumerated its 66 vertices, comprising 12 Latin squares and 54 fractional arrays. A common law uses the same weights for every block. A more permissive calculation chooses weights separately after seeing each block. Linear extrema over each cube occur at vertices. Additional baseline equalities can require mixtures. We verified 32 constrained endpoints with both policy baseline expectations fixed at their product values.

The planner in the next calculation sees empirical pair records without block labels. We encoded complete generator paths, joined all three pair supports and checked every possible triple. The join added no triples. Of 13,824 labeled occurrences per panel, respectively 10,969, 10,911, 11,034 and 10,733 triples were distinct in table order. Only 63, 60, 40 and 52 of 512 blocks shared any pair with another block. A complete path can therefore reveal its block. The small interval widths may depend heavily on this sparsity. Shared pairs could still move mass between blocks. We therefore solved the linked components with pair-count constraints. Integer dual bounds coincided with attainable blockwise extrema for all 16 endpoints with no baseline constraint. Appendix A gives the argument.

A common array cannot tailor its weights to a particular realization. Block-specific arrays can. Once block labels are removed, an optimizer may also exchange weight across linked blocks. Agreement between their extrema in this sample requires a certificate. There is no general reason for the three optimization problems to coincide.\note{B22.20, enumeration and component checks. The 66 vertices concern the three-label line-sum polytope prior to imposing extra equalities.}

We applied this optimization to both policies on each panel. The endpoints in Table 3 provide the benchmark against which we judge the less detailed reports that follow.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 3. Full panels, weekly unserved-energy difference in MWh.}
\hint{These are sharp ranges for laws preserving the observed pair distributions on the stored loss tables. Endpoints are rounded to the nearest 0.001 MWh for display. No baseline constraint is imposed in the last column.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{Policy} & \textbf{L} & \textbf{R} & \textbf{Sharp interval}\\\midrule

2024a & Foresight & \ensuremath{-}0.790 & \ensuremath{-}0.758 & [\ensuremath{-}0.894, \ensuremath{-}0.603]\\

2024a & Causal & \ensuremath{-}0.530 & \ensuremath{-}0.491 & [\ensuremath{-}0.636, \ensuremath{-}0.342]\\

2024b & Foresight & \ensuremath{-}12.538 & \ensuremath{-}12.564 & [\ensuremath{-}12.795, \ensuremath{-}12.468]\\

2024b & Causal & \ensuremath{-}12.133 & \ensuremath{-}12.146 & [\ensuremath{-}12.412, \ensuremath{-}12.062]\\

2025a & Foresight & \ensuremath{-}2.498 & \ensuremath{-}2.581 & [\ensuremath{-}2.705, \ensuremath{-}2.200]\\

2025a & Causal & \ensuremath{-}2.331 & \ensuremath{-}2.349 & [\ensuremath{-}2.531, \ensuremath{-}1.998]\\

2025b & Foresight & \ensuremath{-}60.450 & \ensuremath{-}60.509 & [\ensuremath{-}60.686, \ensuremath{-}60.179]\\

2025b & Causal & \ensuremath{-}60.161 & \ensuremath{-}60.220 & [\ensuremath{-}60.426, \ensuremath{-}59.883]\\

\bottomrule\end{tabular}\tabend
\end{table}

All eight intervals favor CA. In the closest case the advantage can be only 0.342 MWh. Exact sign identification does not imply that the illustrative margin is met.\note{B22.20, summary rows 1–8 and components rows 1–16.}

The 2024a foresight endpoint nearest zero is about 0.603 MWh below it. Even the most favorable value for CA in that row falls short of a 1 MWh advantage. By comparison, both endpoints for 2025b are far from zero. The panels use the same measurement rule. Their distances to the decision boundary differ by orders of magnitude.

An upper bound on the original library places no restriction on a combination whose loss was never priced. The following comparisons first weaken the report while keeping the library fixed, then expand the library while keeping the report fixed.

\minor{Changing the report on a fixed library}

Hold fixed the scenarios, dispatch results and both product-law baseline expectations. Require each area's complete weekly path distribution to stay fixed. For each area take the maximum offline thermal MW over 168 hours and record the bin containing it, using intervals \([j\Delta,(j+1)\Delta)\). We ask whether even the joint distribution of the three binned peaks leaves room for opposite signs. This exploratory test was designed after inspecting Table 3.

Within each equally weighted block, mix P with a uniform distribution on the three triples \((i,b(i),c(i))\) for permutations \(b,c\). Each label appears once per area, so every single-area distribution is unchanged. Among 36 choices take the one minimizing or maximizing the weekly foresight gap. If two or more areas change bin across their labels, keep P. Otherwise the triple of bins has at most one varying coordinate and its entire distribution follows from the corresponding single-area marginal. Thus the mixture preserves the joint histogram within every block. Optimize the mixture fractions in \([0,1]\) across blocks for the same direction subject to both baseline equalities. Recover fractional weights by rational elimination, then apply the resulting law unchanged to causal dispatch. These are feasible witnesses. The search is restricted and need not attain sharp extrema.

A permutation can alter existing-grid loss even when its area inventories and peak bins are identical. One change of block can be balanced by one or more changes elsewhere. The two baseline equations constrain those compensations across the sample. They do not require the baseline to stay the same in every block.\note{B22.21, post hoc comparison using the B22.20 tables. Positive signs in Table 4 come from actual common distributions.}

Table 4 gives two distributions on each selected panel, one for each direction of the comparison. Reading across a row is essential because both operating policies must evaluate the same distribution.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 4. Common-law witnesses at 500 MW resolution, MWh per week.}
\hint{Columns group the two policies under each fitted distribution.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{First, F} & \textbf{First, C} & \textbf{Second, F} & \textbf{Second, C}\\\midrule

2024a & \ensuremath{-}3.330 & \ensuremath{-}3.070 & +2.299 & +2.554\\

2024b & \ensuremath{-}15.501 & \ensuremath{-}15.084 & \ensuremath{-}10.156 & \ensuremath{-}9.762\\

2025a & \ensuremath{-}5.838 & \ensuremath{-}5.647 & +1.240 & +1.442\\

2025b & \ensuremath{-}63.271 & \ensuremath{-}63.022 & \ensuremath{-}58.265 & \ensuremath{-}57.970\\

\bottomrule\end{tabular}\tabend
\hint{F denotes foresight and C denotes causal dispatch. First and second identify different distributions, each applied without change to both policies.}
\end{table}

The matched baselines in 2024a are 455.691 and 456.980 MWh, and in 2025a 1,119.091 and 1,120.958 MWh. Neither law in either reversal clears the 1\% condition under either policy. At 250 MW this construction gives opposite signs only in 2024a. At 1,000 MW both a panels again admit opposite signs. A failed search supplies no guarantee, no threshold and no inference for an unseen week.\note{B22.21, exact witness checks, keys ending in /500/1 and /500/\ensuremath{-}1.}

Adding all three full path-pair tables at their product values retains the original product distribution P, even with the coarse joint histogram and baseline constraints in place. The resulting set is contained in the larger pair-only set bounded in Table 3. Hence every remaining law favors CA under both policies. Full pairs alone need not determine the joint histogram of three peaks. The inclusion follows from retaining both reports. This establishes an incremental sign result on two panels with the same inputs. How much of that gain comes from the near recovery of simulation blocks remains open.

At 500 MW the four panels occupy 53, 63, 54 and 48 joint bins. The largest contains respectively 7,240, 7,274, 7,303 and 8,019 of 13,824 equally weighted occurrences. The two fitted laws put positive permutation weight on 87 and 99 blocks in 2024a, 80 and 82 in 2024b, 96 and 95 in 2025a, and 77 and 70 in 2025b. A positive weight need not change a loss. Weekly peaks alone discard the time of stress.

Two areas may reach their weekly peaks on different days. We therefore asked whether the reversal depended on discarding the time at which an area reached its peak.

\kw{Simultaneous stress.} In a further retrospective control we keep the peak constraint and also match the joint histogram of all three areas' binned outages separately at every hour. We permit mixing only if at each hour at most one area varies in bin across labels. The varying area may change between hours. This preserves all 168 histograms by the same marginal argument, which we checked by directly counting the triples. It need not preserve their sequence across hours.

At 500 MW, the two laws for 2024a give (\ensuremath{-}2.245, \ensuremath{-}1.983) and (+0.446, +0.704) MWh in foresight and causal order. For 2025a they give (\ensuremath{-}4.811, \ensuremath{-}4.626) and (+0.052, +0.248). The change of sign survives, with a particularly small positive gap in 2025a. Neither direction clears 1\% in either panel. All four positive gaps also fall below 1 MWh. The two laws give positive permutation weight to 74 and 69 blocks in 2024a and 74 and 71 in 2025a, out of 512 each. These histograms leave within-bin covariance unrestricted by the bins themselves. At 250 MW this restricted search finds no reversal on any panel. At 1,000 MW it finds reversals on the same two panels. The comparison with Table 3 still holds when the hourly constraints are retained. These are pointwise facts about the rounded benchmark (B22.21 hourly checks, keys containing /500/).

\kw{Do unit identities explain the result?} Replace each complete area history by the vector of its 168 hourly offline totals at the original kW precision. Fix the three joint distributions of paired vectors, with no baseline, histogram or individual unit constraints. Restrict candidate histories to the same stored occurrences. The eight upper bounds are unchanged to the integer numerator, even though 2024b now has 10,902 distinct triples and 2025b has 56 linked blocks. The blockwise maximizing laws remain feasible. For upper bounds the same price inequalities and conditional splitting in Appendix A apply, taking the maximum gap over duplicate aggregate triples in isolated blocks. The result removes unit identifiers while retaining very detailed chronology. Only 40 to 63 blocks per panel share a pair. Neither separately released hourly histograms nor unobserved histories are covered.

Let \(z_{a,t}\) denote unavailable thermal kW in area \(a\) at hour \(t\). A weekly key is the ordered vector \((z_{a,1},\ldots,z_{a,168})\). A pair key joins two such vectors before frequencies are counted. In contrast, a release of 168 histograms of \((z_{A,t},z_{B,t},z_{C,t})\) need not link any row at one hour to a row at the next.

This distinction matters even when exact area totals happen to reproduce the price bounds of the generator-level calculation. A change in unit identity can change which branch is congested. The finite certificate rules out enough such changes to settle a sign only on the specified library. It supplies no physical equivalence between units at different buses.\note{B22.21 aggregate-pair and hourly controls. Section 8.1 measures how much bus-level variation is hidden within reported bins.}

\minor{Sensitivity to a single sampled block}

Under the historical Student rule all eight L versus R comparisons cleared the baseline equivalence criterion within 1\%. We retain this record of the prespecified decisions and draw no calibrated population conclusion from it. The largest absolute change was 0.08252 MWh, in 2025a under foresight, with adjusted interval [\ensuremath{-}0.252, 0.417]. Every interval for the mirror difference included zero. Common innovations make this contrast relatively precise. In contrast, the 2024a foresight L estimate of \ensuremath{-}0.790 had adjusted interval [\ensuremath{-}45.885, 44.305]. None of the 32 individual estimates under L, R, S and P established a decision under the uncertainty rule.

One omitted block illustrates the sampling risk. Removing block 450 from 2024a and reweighting the remaining blocks uniformly moved the foresight blockwise range to [0.925, 1.216] and the causal range to [1.184, 1.478]. Both now favor CB. Across all 512 single deletions per panel, 22 in 2024a and 11 in 2025a gave CB the advantage for all blockwise choices under both policies. Both b panels retained CA throughout. The samples overlap and the target pair reports change. Deletion frequencies are sensitivity counts, with no interpretation as future failure probabilities.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{One block compared with a certificate}

\tabstart\begin{tabular}{@{}lrr@{}}\toprule
2024a, MWh & Full panel, Table 3 & Block 450 omitted, blockwise\\\midrule
Foresight & \([-0.894,-0.603]\) & \([+0.925,+1.216]\)\\
Causal & \([-0.636,-0.342]\) & \([+1.184,+1.478]\)\\\bottomrule
\end{tabular}\tabend
\end{table}

The two columns refer to different empirical reports. A sign change under deletion is entirely compatible with the validity of the original bound. It is evidence against using that bound alone for a decision beyond the observed sample.\note{B22.20 inference and deletion checks. Appendix B reports the additional exploratory vertex comparisons.}

\minor{Linking observations across hours}

A planner might respond to the reversal under hourly histograms by linking outage measurements over time. We tested that response on exactly the same occurrence libraries. Then we generated two new libraries without selecting near ties. This separates what the report can hide from how often these particular samples place the alternatives close together.

Let H fix the distribution of each area's joint generator trajectory, both baseline expectations and the 500 MW three-area histograms for the peaks and each hour separately. These are the product values. The first extension adds the distribution of each ordered pair of distinct areas' bins at hours \(t,t+d\) for each valid \(t\), successively taking \(d=6,24,48\) hours without wrapping. With all three lags the restricted construction of Section 7.3 retained 426 eligible blocks in 2024a and 423 in 2025a. In 2024a its positive law still gave +0.100 and +0.361 MWh. In 2025a the corresponding values were \ensuremath{-}0.032 and +0.165 MWh. That search failed to put CB first under both policies in 2025a.

\kw{A stronger counterexample.} Consider reporting the entire joint distribution of the three binned weekly paths. This fixes every lagged table, at every lag. It also fixes the joint distribution of the three binned peaks because taking maxima commutes with binning. Within each 27-cell block view the product distribution as 27 equal slots. Choose one area and reassign its labels bijectively across slots, permitting a reassignment only if the incoming and outgoing labels give the identical 168-bin sequence in that area. The other two labels stay in place. Each slot retains the same binned triple path. Each area retains its original inventory of generator histories because the reassignment is a permutation. The underlying joint generator history can change, and it stays in the original 27-cell library.\note{B22.22 lag and within-block reassignment experiments. A joint path report keeps the order of every bin in all three areas, not just contemporaneous frequencies.}

With the binned paths fixed, the assignment can change only the identities of the histories behind the bins. This restriction makes it possible to search for a reversal without recomputing the dispatch for every candidate assignment.

For each choice of area we solved a linear assignment problem with weekly gap as cost, separately for minimization and maximization. Keep the best of the three assignments and the unchanged assignment per block. Mix the chosen distribution with the product law at a block-specific rate, constrained to match both policy baselines across blocks. Apply the same weights to causal dispatch. We added this search after the protocol was locked. Its existence claims were checked by exact counting and rational summation.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 5. Opposite rankings with complete joint 500 MW trajectories fixed.}
\hint{Each entry is the expected CA minus CB loss in MWh per modeled week.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{CA law, F} & \textbf{CA law, C} & \textbf{CB law, F} & \textbf{CB law, C}\\\midrule

2024a & \ensuremath{-}3.651 & \ensuremath{-}3.395 & +1.713 & +1.976\\

2025a & \ensuremath{-}5.697 & \ensuremath{-}5.529 & +1.171 & +1.383\\

\bottomrule\end{tabular}\tabend
\hint{F and C denote policies. CA law and CB law identify the gap direction targeted by the search. The same two baselines as in the product law are retained.}
\end{table}

Both directions now clear 1 MWh. Neither clears the 1\% condition. Even a complete record of the binned chronology can hide enough dependence within bins to change the strict decision. The failure in 2025a of the simpler search at 48 hours was therefore a limitation of the search itself.\note{B22.22, witness and verification records, rows marked swap for the two a panels.}

The CB laws move 9.39\% and 10.45\% of occurrence probability in total variation from the product law. Their maximum occurrence probability is three times the product weight. Along those two particular line segments the last policy reaches zero after 2.88\% and 7.09\% moves respectively. Strict reversal under both policies requires moving past that contact. These are constructive upper bounds on distances to contact. They do not solve a minimum-distance problem.

Binning discards magnitude as well as timing. To separate those effects we returned to the original hourly measurements and tested whether an unrounded measure of association would settle the ranking.

\kw{An alternative report.} Keep H and add the three contemporaneous cross-products of unbinned area outages in expectation for each hour. This fixes the hourly cross-area covariances since H fixes the means. Against the negative product gaps, exact feasible laws give (+1.519, +1.785) MWh in 2024a and (+0.902, +1.109) in 2025a. Each moves about 80\% of occurrence probability. These highly concentrated laws establish compatibility only. We have not shown that a single reversal preserves both the extra covariance constraints and the entire joint binned chronology.

For two areas and a fixed hour, the area inventories fix \(E_q z_{A,t}\) and \(E_q z_{B,t}\). Thus

\[
\operatorname{Cov}_q(z_{A,t},z_{B,t})=
E_q[z_{A,t}z_{B,t}] - E_q[z_{A,t}]E_q[z_{B,t}]
\]

has only one free term. There are three pairs and 168 hours, giving 504 cross-product equations before dropping any dependencies. They constrain contemporaneous linear association without specifying the law of the ordered sequence of pairs.

For example, two binary area paths could have independent fair states at every common hour, while the second area copies the previous state of the first. If the first area is independent over hours and the second starts with a fresh fair draw, both areas separately retain the independent path law. Each same-hour covariance is zero, but the one-hour lag is perfectly informative.\note{B22.22 covariance experiment. The binary example illustrates a limitation of contemporaneous information and makes no empirical claim about generator dynamics.}

\minor{Resolution and the recovery of sample identities}

For each width, keep H and add the three distributions of pairs of complete weekly traces of binned area outages. All bins start at zero. Successive halving produces nested partitions. For each policy a feasible positive gap disproves a uniform CA claim, since the product gap is negative. A strictly negative upper bound proves it over the entire stored support. We use integer prices as in Appendix A, checking domination on every occurrence, including those given zero probability by an optimizing law.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 6. Resolution dependence on the two ambiguous panels.}
\hint{Each cell gives foresight and causal gaps in that order. A witness uses one common law. Upper bounds are separate by policy, rounded upward to three decimals. The last two widths are exploratory refinements.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Width} & \textbf{2024a, F} & \textbf{2024a, C} & \textbf{2025a, F} & \textbf{2025a, C}\\\midrule

500 MW & +1.713 & +1.976 & +1.171 & +1.383\\

250 MW & +0.114 & +0.375 & \(\le -1.060\) & \(\le -0.840\)\\

125 MW & \(\le -0.215\) & +0.046 & \(\le -1.683\) & \(\le -1.475\)\\

62.5 MW & \(\le -0.459\) & \(\le -0.195\) & \(\le -1.683\) & \(\le -1.475\)\\

\bottomrule\end{tabular}\tabend
\hint{A positive entry is a feasible score. An inequality is an upper bound. The 2025a entries at 62.5 MW inherit the 125 MW bounds by inclusion. F and C denote policies.}
\end{table}

At 125 MW the same law giving +0.046 under causal dispatch gives \ensuremath{-}0.217 under foresight. The finer witnesses are far from uniform. At 250 MW in 2024a the fitted distribution moves 77.5\% of occurrence mass. This result gives the coarsest successful resolution \kw{among these four widths} for each policy on these panels. It does not establish a continuous threshold or an optimal measurement design.\note{B22.22, price and direct readback records.}

How much of the success depends on reconstructing the sample? In 2024a, among 41,472 pair occurrences (three pairs per occurrence), the share whose pair key occurred in only one block rose from 33.4\% at 500 MW to 66.3\%, 80.9\% and 92.5\% at the successive finer widths. Many blocks still share at least one key. The counts describe potential linkage and do not prove uniqueness of a law.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Figure 4. Pair occurrences linked to only one block in 2024a}

\begingroup\centering\noindent\begin{tikzpicture}[x=1cm,y=.65cm,font=\small\sffamily]

\fill[ocean] (0,0.0) rectangle (2.3379999999999996,0.56);\node[right] at (2.3379999999999996,0.27) {33.4\%};

\node[left] at (0,0.27) {500 MW};

\fill[ocean] (0,-1.42) rectangle (4.641,-0.8599999999999999);\node[right] at (4.641,-1.15) {66.3\%};

\node[left] at (0,-1.15) {250 MW};

\fill[ocean] (0,-2.84) rectangle (5.663,-2.28);\node[right] at (5.663,-2.57) {80.9\%};

\node[left] at (0,-2.57) {125 MW};

\fill[ocean] (0,-4.26) rectangle (6.475,-3.6999999999999997);\node[right] at (6.475,-3.9899999999999998) {92.5\%};

\node[left] at (0,-3.9899999999999998) {62.5 MW};

\end{tikzpicture}\par\endgroup
\end{figure}

We therefore ran a separate control with no new cross-hour links between areas. Keep the individual area paths and both baselines. Refine just the joint hourly and peak histograms. At 62.5 MW the upper bounds in 2024a are \ensuremath{-}0.450 and \ensuremath{-}0.190 MWh. At 250 MW in 2025a they are \ensuremath{-}0.959 and \ensuremath{-}0.764 MWh. Thus each panel can be resolved without reporting pairs of complete area histories at its successful width. The two menus impose different constraints. The individual path inventory and peak data still carry chronological information, and sparse support remains relevant.\note{B22.22, linkage and resolution controls. Each occurrence is counted once for each area pair. A unique block can contain many occurrences of the same key.}

\minor{A check on July calendars}

The August panels used to study resolution were selected for their ambiguity. To check whether the same problem arose on other dates, we moved the comparison to July 10–16 in 2024 and 2025. After design review we replaced adjacent August windows with these July windows and doubled the number of blocks per year to 512, using one panel per year. We retained the same 27 combinations, dispatch model and hydro convention excluding pumping. The existing nonnegative hydro mapping set 20 negative SRP readings in the July 2025 window to zero before scaling. It does not model those hours as net withdrawals. No selected hours were missing. These are 27,648 new weekly scenarios conditional on two calendar windows from years used before. Every panel was retained. Neither week provides independent full-year validation.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 7. New July panels, MWh.}
\hint{Block standard errors describe sampling variability of the product mean. The last column bounds every law matching H on that panel. Upper bounds are rounded toward positive infinity.}\smallskip

\tabstart\begin{tabular}{@{}lrrrr@{}}\toprule

\textbf{Panel} & \textbf{Policy} & \textbf{Product gap} & \textbf{Block SE} & \textbf{H upper bound}\\\midrule

2024j & Foresight & \ensuremath{-}15.788 & 23.676 & \ensuremath{-}9.436\\

2024j & Causal & \ensuremath{-}16.005 & 23.675 & \ensuremath{-}9.455\\

2025j & Foresight & \ensuremath{-}5.495 & 15.779 & \ensuremath{-}2.305\\

2025j & Causal & \ensuremath{-}5.442 & 15.801 & \ensuremath{-}2.225\\

\bottomrule\end{tabular}\tabend
\end{table}

H also certifies CA in the two August b panels. The July results do not replicate the reversals or demonstrate that adding lags improved the decision. Both product means in each week lie less than one estimated standard error from zero. A conditional guarantee over these reports is insufficient evidence for choosing a project in service.\note{B22.22, readback and H price records.}

\minor{Which histories has the library excluded?}

The July comparison concerns the weeks drawn into the sample. There is a separate question about combinations that never appeared in it. A library can look complete at the resolution of the report while omitting many combinations of generators.

There are two distinct joins. First, form triples of binned weekly paths for which all three pairs occur. Second, replace each binned path by every distinct generator history assigned to that bin sequence in its area. For a compatible binned triple \((a,b,c)\), if the three numbers of preimages are \(m_A(a),m_B(b),m_C(c)\), it contributes \(m_A(a)m_B(b)m_C(c)\) potential unit-level triples. These products count candidates only. Other equalities can prevent positive mass on a candidate.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 8. Support expansion in 2024a.}
\hint{The original library contains 10,969 distinct generator triples. The last column subtracts these from the outer count.}\smallskip

\tabstart\begin{tabular}{@{}lrrr@{}}\toprule

\textbf{Width (MW)} & \textbf{Observed bins} & \textbf{New bin triples} & \textbf{New unit triples}\\\midrule

500 & 932 & 0 & 1,871,703,035\\

250 & 2,787 & 5 & 735,362,572\\

125 & 4,640 & 0 & 316,841,347\\

62.5 & 7,184 & 5 & 57,832,718\\

\bottomrule\end{tabular}\tabend
\end{table}

A join can be closed at the reported resolution while missing many generator combinations underneath it. Enlarging support while keeping report targets fixed preserves the existing counterexamples. It can invalidate a guarantee. We do not assign a dispatch score or probability to any uncomputed combination.\note{B22.22, control and lift records, 2024a.}

One reported triple with ten eligible histories per area has a thousand potential generator triples. Seeing that one reported triple a hundred times does not mean the other combinations have been scored. Table 8 shows why testing only for new binned keys can miss the more consequential change in support.

As a further check we assigned distinct generator paths within each area to random groups. Repeated paths always received the same group. We chose group counts using only the proportion of pair occurrences belonging to a single block, matching the physical share to within one percentage point. For each of three random seeds at each of the four target shares, adding the random pair reports to H certified CA under both policies. At the 500 MW target these partitions retained 9,874–10,047 distinct triples versus only 932 physical bin triples. They give a much finer description in that respect. Matching the share alone does not isolate the influence of chronology. A report without physical ordering can constrain a finite library enough to recover a decision.

Suppose the reason finer bins succeed is that they better encode a persistent physical shortage. Then partitions that group unrelated histories could be expected to lose important information. The random partitions did not lose the sign in this test. But they retained many more distinguishable joint outcomes, allowing more frequencies to be fixed.

A stronger comparison would match the number of occupied triples, their multiplicities and the cross-block linkage structure before comparing physical and random partitions. Even that comparison would remain conditional on which unit combinations had been evaluated. Testing the omitted combinations directly addresses a different vulnerability.\note{B22.22, random grouping controls. Three seeds at each of four target shares. No equivalence of the physical and random partitions is claimed.}

\major{New combinations}{The cost of reversing a ranking under exact reports}

The resolution tests leave two explanations for the success of a detailed report. Its timing information might constrain the flows that matter to the comparison. Alternatively, its categories might simply identify the small set of histories used to compute the losses. We can separate these explanations by preserving the reported categories and recombining generator histories that the report treats as interchangeable.

\minor{Recombining existing histories}

A new combination can invalidate an old set of prices even when every feasible law still favors the same project. We therefore tested the old prices first. We then asked whether any law could reach a tie or a strict reversal after all the original report constraints were imposed.

\kw{Protocol.} We returned to the two previously identified hard panels at their coarsest tested pair resolution that certified CA under both policies. The primary comparison used 2024a at 62.5 MW. The second used 2025a at 250 MW. These panels were selected in light of Table 6. Their widths differ, so the comparison cannot isolate the effect of year. Both tests preserve the original target probabilities. Assigning positive reference weight to the added scenarios would have changed the question.

Consider two occurrences in different simulation blocks. Exchange the entire generator history in one area when its unit states differ but the two area paths have identical bins at every hour. Each original slot keeps its own joint sequence of three binned traces. Both slots together retain their original inventory of area histories. As a result any sum of area prices and joint binned prices cancels in the exchange. Baseline losses need not cancel. For this reason we generate both incoming triples but subsequently choose weights over the entire expanded library subject to the two exact baseline equalities. The new weights need not be multiples of the proposed swaps.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Exhibit 3. A swap in area A}

\[
(a,b,c),\ (a',b',c')\quad\longrightarrow\quad
(a',b,c),\ (a,b',c').
\]
\end{figure}

If \(a\) and \(a'\) share the same bin sequence, the observed triple in each slot is unchanged at that resolution. The pairs of generator paths may have changed. A slot can therefore carry a loss that the original calculation never evaluated.\note{B22.23 design. The operation preserves a joint binned report by construction. Matching baseline expectations requires the separate optimization.}

We selected 4,096 eligible exchanges uniformly without replacement per panel. We took another 4,096 by weighting the absolute change in unavailable area capacity at each hour by system stress in the two original slots. Stress was the positive part of demand plus 100 MW less available supply before storage, evaluated systemwide. We kept up to four high scores per area and first slot before taking the global leaders. Neither rule used the new dispatch outcomes. The two arms shared one exchange across both panels. The guided sample covered 104 of 512 blocks in 2024a and 86 in 2025a, with no area C replacements in the latter. This design probes failure. It cannot estimate the prevalence of failure in a population.

Counting unique combinations matters. The exchanges added 8,178 and 8,706 distinct generator triples. They introduced no new binned triple. For comparison, exchanging histories within one block can add nothing because all 27 combinations were present originally. The largest differences between two histories in the same class were 60 and 242 MW in area totals, but 355 and 410 MW at a single bus. A fine area report can conceal a change in the location of a large outage.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Distinct generator histories before and after the exchanges}
\tabstart\begin{tabular}{@{}lrrr@{}}\toprule
Panel & Distinct original & Added & Expanded\\\midrule
2024a & 10,969 & 8,178 & 19,147\\
2025a & 11,034 & 8,706 & 19,740\\\bottomrule
\end{tabular}\tabend
\end{table}

Both sets of additions are small compared with the number of generator combinations compatible with binned pair keys. The search can demonstrate a failure using one admissible set. Passing this search would leave most possible violations untested.\note{B22.23 sample and audit records. Counts refer to ordered triples of whole area generator histories after removing duplicates. Zero new reported triples entered the expansion.}

We can assess the additions in two stages. First we ask whether the original bound remains valid for each new history. If it fails, we can still limit the overall effect by the probability these histories receive.

\kw{A bound using the new probability mass.} Let \(S\) be the original support, \(T\) the additions, \(g\) one policy's weekly gap and \(v\) the frozen linear price including its original rounding correction. Its expected value is fixed at \(U<0\) by the reports. Suppose \(g\le v\) on \(S\). Define

\[
e=\max\{0,\max_{t\in T}(g(t)-v(t))\}.
\]

For any feasible distribution \(q\), pointwise comparison and summation give

\[
E_q[g]\le U+e\,q(T).
\]

If \(e>0\), contact with zero requires \(q(T)\ge -U/e\). If \(e=0\) the old certificate extends unchanged. The correction is the least nonnegative constant for these prices on the specified additions. It can be wasteful, since a high residual on one triple may be incompatible with appreciable probability there. We therefore also refitted all prices. This bound requires no positive reference weight on the added columns. The interior argument of Section 4.2 would require such a qualification.

On every old cell the indicator \(1_T\) vanishes. On every new cell \(g-v\) is at most \(e\). Hence \(g\le v+e1_T\) everywhere. Sum against the candidate law and use the report equality \(E_q v=U\). Any smaller nonnegative constant would fail at a maximizing new cell when \(e>0\).

A violated inequality establishes a defect in this particular price vector. A second price vector can still dominate the augmented table, and other equalities might force the offending cell to have zero probability. Neither the number of failed columns nor the largest residual by itself proves a reversal.\note{Extension23.extendWithSlack, leastSlack, massPenalty and necessaryMass. Numerical checks in B22.23 are separate from those algebraic results.}

To determine whether a failed price bound corresponds to an actual reversal, we solved the ranking problem again on each expanded library. The distinction between separate policy maxima and a common distribution is decisive in interpreting Table 9.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 9. Maximum CA minus CB loss on the augmented libraries.}
\hint{Each entry is a rationally verified lower and upper bracket on a maximum in MWh per week, rounded outwards. Pair denotes H plus the three pairwise weekly reports. Joint denotes the complete distribution of the three binned weekly paths. Both include area inventories and baseline expectations.}\smallskip

\tabstart\begin{tabular}{@{}lrrr@{}}\toprule

\textbf{Panel} & \textbf{Report} & \textbf{Foresight} & \textbf{Causal}\\\midrule

2024a, 62.5 MW & Pair & [\ensuremath{-}0.09749, \ensuremath{-}0.09748] & [+0.16490, +0.16491]\\

2024a, 62.5 MW & Joint & [\ensuremath{-}0.26957, \ensuremath{-}0.26956] & [\ensuremath{-}0.00645, \ensuremath{-}0.00644]\\\midrule

2025a, 250 MW & Pair & [+1.48080, +1.48081] & [+1.68163, +1.68164]\\

2025a, 250 MW & Joint & [+1.10712, +1.10713] & [+1.28028, +1.28029]\\

\bottomrule\end{tabular}\tabend
\end{table}

The feasibility witnesses and majorants use micro-MWh loss tables. Prices are recomputed separately for each objective. Figure 5 uses one law for both policies.\note{B22.23, receipts for the independent integer checks, rows pair and joint by policy.}

In the primary panel, the frozen pair prices failed on 435 new columns for foresight and 483 for causal dispatch. After refitting, foresight retained a negative upper bound. Under causal dispatch the product gap of \ensuremath{-}0.49603 MWh and a feasible gap of +0.16491 MWh have opposite signs. That same positive-gap law gives \ensuremath{-}0.09915 MWh under foresight. It assigns 31.89\% to the new combinations. Its largest occurrence weight is fifteen times a product weight. This is a change of strict preference under one policy. It cannot be a reversal common to both policies. It does not meet either the 1 MWh or 1\% materiality test.

The complete joint report excludes that causal reversal on precisely the same enlarged library. Its bound is only about 6.45 kWh per week below zero. Even if the tables are read as exact, the joint sign could be lost on a larger support. The gap between the joint and pair maxima is evidence about three-area dependence conditional on the chosen bins and library. It supplies no general requirement to collect all three trajectories together.

The second panel gives a different answer. Here a single distribution is enough to reverse both comparisons even after we require the full joint report. This is the example introduced in Section 1.

\kw{Changing support at 250 MW.} On the 2025a panel, secondary in the support test and primary in the distance test, the 250 MW pair report originally gave upper bounds of \ensuremath{-}1.06087 and \ensuremath{-}0.84093 MWh. On the same library the joint report is at least as restrictive. On the enlarged support the original product law still gives \ensuremath{-}2.46630 and \ensuremath{-}2.26984 MWh. The law maximizing the foresight gap to within 0.000002 MWh under the joint report gives \kw{+1.10713 and +1.28021 MWh}. Both signs switch, both gaps exceed 1 MWh in each direction, and neither displayed law reaches 1\% of the matched baseline losses of 1,119.09 and 1,120.96 MWh. The original negative bounds and the new positive witness answer different questions because the original support excluded the new combinations.

\begin{figure}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Figure 5. Two laws with identical reports in 2025a}

\begingroup\centering\noindent\begin{tikzpicture}[x=2.35cm,y=.82cm,font=\small\sffamily]
\draw[hair] (0,-.4)--(0,2.8);
\foreach \l/\y/\a/\b in {Foresight/2/-2.46630/1.10713,Causal/.65/-2.26984/1.28021}{
\node[left] at (-2.72,\y){\l};
\draw[slate,line width=.8pt] (\a,\y)--(\b,\y);
\fill[ocean] (\a,\y) circle(2.7pt) node[above]{\a};
\fill[clay] (\b,\y) circle(2.7pt) node[above]{+\b};}
\node[below] at (0,-.25){0};
\end{tikzpicture}\par\endgroup
\hint{Gap in MWh per week. Green marks the product law. Rust marks the same adverse law in both rows. Table 9 instead optimizes each row separately.}
\end{figure}

The adverse law places 38.90\% of its probability on 1,847 added combinations. After merging repeated generator triples its total variation from the product is 72.45\%. Of those additions with positive weight, 1,749 came only from the random sample, 83 only from the guided sample and 15 from both. This does not establish what either sample would achieve alone. In particular, the frequency of a combination in the search does not constrain its fitted weight. Nothing here establishes that a weather-conditioned outage process would produce this distribution.\note{B22.23, 2025a joint report, foresight objective, both policies read back at one rational witness.}

\kw{What changed inside a bin?} Following the results review we compared each positively weighted addition with its first sampled source slot. Let \(d_b\) be the change in unavailable MW at bus \(b\) in one hour. Its absolute net change is \(|\sum_b d_b|\). The offsetting amount is \((\sum_b|d_b|-|\sum_b d_b|)/2\), the smaller of total increases and decreases. Positive offsetting amounts mean that the area total conceals simultaneous changes in opposite directions at different buses. They do not imply that capacity was physically moved.

For the change \(\delta_{b,t}\) in unavailable MW at bus \(b\), define the two hourly quantities

\[
N_t=\left|\sum_b\delta_{b,t}\right|,\qquad
O_t=\tfrac12\left(\sum_b|\delta_{b,t}|-N_t\right).
\]

If the total increases sum to \(P_t\) and the absolute decreases sum to \(D_t\), the offset \(O_t\) equals \(\min(P_t,D_t)\). This makes it impossible to attribute the same displaced capacity twice. Summing over one-hour periods produces MW-hours of capacity change.

In 2025a, 976 of the 1,847 additions showed net changes without offsetting changes. The other 871 had both, accounting for 18.15\% of total probability. No positive-weight addition differed only through offsetting changes with an unchanged hourly total. Comparing instead with each eligible sampled origin that maximizes offsetting changes raises 871 to 872. In the 2024a causal pair witness, 1,314 additions had only net changes, 340 had both, and one had offsetting changes alone. That last example kept the area total exactly fixed while offsetting 980 MW-hours across buses over the week. These comparisons concern capacity profiles. They do not allocate the gap in unserved energy between location and magnitude.\note{B22.23 location comparison. Several original slots can generate one new triple. The reference comparison uses the first sampled origin and checks alternative origins.}

\minor{Probability assigned to new combinations}

For the 2024a causal pair report, a failed price and a large adverse redistribution leave a practical question. Would even a small probability on the added scenarios matter? We explored this after observing the reversal. Let \(a\) be the indicator of the new combinations. Minimize \(E_q[a]\) subject to the same pair report and \(E_q[g]\ge0\). Since the original law is feasible for the report, has zero exposure and gives a negative gap, mixing any strictly positive solution with that law reaches equality with less exposure. Thus we can solve for a tie. Conversely mixing a tie with the positive witness gives a strict reversal arbitrarily close to the tie's exposure. The minimum for contact is the infimum for a strict reversal.

The simple bound in Section 8.1 gives a necessary exposure of 0.04051\%. Repricing the exposure objective sharpens that bound. We verified a pointwise inequality \(-a\le v+\lambda g\) with \(\lambda<0\), where \(v\) has fixed expectation under the report. Every law reaching or crossing zero then has \(E_q[a]\ge -E_q[v]\). Together with a rational law attaining an exact tie, this places minimum exposure between \kw{0.55065\% and 0.55084\%}. The tie uses just 22 of the added combinations.

This percentage is easy to misinterpret. The optimization permits extensive redistribution among old histories without charging it to exposure. Even after merging identical generator triples, the tie law differs from the product by 54.98\% in total variation. With occurrence labels retained, the figure is 68.19\%. Neither figure is a minimum total variation distance. The change in support tests the robustness of a report, while a bound on all changes to probability would test a different assumption.\note{B22.23 contact and movement records. This test is for 2024a causal dispatch at 62.5 MW with pair reports. It cannot establish a common reversal.}

\minor{Minimum total probability movement}

The 2025a law in Section 8.1 was selected for a large gap. It moved 72.45\% of the probability after merging repeated histories. A planner could reasonably ask whether the reversal depends on a redistribution that large. To answer, we changed the objective while keeping the same support and reports.

Write \(p\) for the original product weights and \(q\) for the competing law, aggregated on distinct triples of generator histories. For a threshold \(t\) in MWh define

\[
r(t)=\min_{q\in\mathcal F}\left\{\frac{1}{2}\sum_i |q_i-p_i| :
E_q[g_s]\ge t\text{ for every required policy }s\right\}.
\]

Here \(\mathcal F\) imposes all report equalities, including the two baseline expectations. The primary comparison requires both policies simultaneously. The secondary comparison in 2024a considers causal dispatch alone because foresight already has a negative upper bound. At zero, contact permits a tie. Below this radius a common weak preference for CB is impossible. One policy on its own could still prefer CB.

Let \(I_i\) group occurrences of the same ordered triple. Write \(p_i=\sum_{j\in I_i}p'_j\) and similarly for \(q_i\). Then

\[
\sum_i|q_i-p_i|\ \le\ \sum_j |q'_j-p'_j|.
\]

Equality is attainable for a fixed aggregate law if all relevant rows agree within each group. For \(p_i>0\), distribute \(q_i\) proportionally to the original occurrence weights. For \(p_i=0\), use any split. Every change in a group then has the same weak sign. The audit checks identical scores before applying this reduction.\note{B22.24, distinct-triple TV objective. Appendix C reconstructs the certificates directly on the collapsed library.}

A candidate distribution gives an upper bound on the movement required. To rule out a closer distribution we need a lower bound that does not rely on how the candidate was found.

\kw{Calculation and proof.} For equal total mass, half the absolute difference equals the sum of positive changes. Minimizing the sum of variables constrained to exceed both zero and each net increase gives a linear program. The dual bound is particularly simple. Combine report prices and nonpositive multiples of the threshold rows so that every feasible law has \(E_q[w]\le b\). Shift all prices and the right side together until \(w_i\ge-1\) if necessary. For every nonnegative pair of weights,

\[
-(q_i-p_i)_+\le w_i q_i + (-w_i)_+ p_i .
\]

When the price is nonnegative, the right side is nonnegative. For negative prices it equals the price times the change, so the inequality follows from the lower price limit. Summing shows that \(-b-E_p[(-w)_+]\) bounds the distance from below. The numerical audit checks the bound with integer arithmetic and verifies rational feasible laws from above.

\kw{Strict preference.} If a second feasible law strictly exceeds the threshold for every required policy, mixing any positive fraction of that law with the minimizer gives strict preference. Convexity bounds the distance of the mixture by the corresponding average of the distances. Sending the mixing fraction to zero shows that the weak minimum is the infimum for strict preference. That statement requires a strict witness inside each report class. It does not say that the strictly preferred project wins at the boundary.

The finite report set is compact. Its intersection with the weak threshold rows is closed and the absolute-value objective is continuous. The strict witnesses below ensure nonemptiness. This proves attainment for the weak problem. When the reference misses the threshold, an optimum with every gap strictly above it could be mixed back toward the reference and made closer. At least one threshold therefore binds.\note{Radius24.hinge, priceBound, radius, mixCost and strictMix cover integer steps. Compactness and the limiting argument are outside the formal record.}

The weekly bins may hide the difference between several outages beginning together and existing outages continuing through the same hour. The next two controls separate these mechanisms.

\kw{Chronological controls.} For the 2025a joint report at 250 MW we first fixed the histogram of the weekly count of hours in which thermal units start outages in at least two areas. No transition into hour one was inferred. This count was zero in 12,523 of 13,824 original occurrences. We then also fixed the histogram of the number of hours in which at least two areas have a unit down. This includes outages continuing from earlier hours. Both controls preserve count distributions across weeks. They leave the timing and causes of failures open.

Write \(X_{u,h}=1\) for a down unit. Let \(A_{a,h}\) indicate any transition \(0\to1\) in area \(a\) at hour \(h\), and \(D_{a,h}\) any down unit there. The statistics are

\[
C_A=\sum_{h=2}^{168}\mathbf 1\{\textstyle\sum_a A_{a,h}\ge2\},\qquad
C_D=\sum_{h=1}^{168}\mathbf 1\{\textstyle\sum_a D_{a,h}\ge2\}.
\]

The onset histogram has counts 12,523, 1,210 and 91 at zero, one and two respectively. Distinct affected units within one area still contribute a single area indicator. The down count ranges from zero through 168. We constrain two marginal histograms, leaving the joint count distribution and individual hours unrestricted except as implied by the other reports.

In the class with both additional controls, an exact feasible law gives +1.001 MWh under foresight and +1.17581 MWh under causal dispatch. It is feasible under either weaker report as well. This establishes the strict comparison for both thresholds. For the 2024a causal comparison, Section 8.1 supplies the strict witness.\note{B22.24, 2025-both-1.001. These controls are exposure summaries. They cannot diagnose a common cause of failure.}

Table 10 compares the three nested reports at each of two targets. The added probability column describes the particular distribution that attains a minimum in total variation. A separate optimization would be needed to minimize that column alone.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 10. Minimum total variation from the original product law.}
\hint{All rows use the enlarged 2025a library at 250 MW. TV and added probability are percentages. Targets and causal gaps are in MWh. The foresight gap equals the target. Added mass and peak ratio describe one realizing law at each threshold. The ratio compares a stored triple's new and original probabilities, excluding additions whose denominator is zero.}\smallskip

\tabstart\begin{tabular}{@{}lrrrrr@{}}\toprule

\textbf{Target} & \textbf{Report} & \textbf{TV, \%} & \textbf{Added, \%} & \textbf{Peak ratio} & \textbf{C gap}\\\midrule

0 & Joint & 3.51187 & 2.282 & 8.00 & +0.1820\\

0 & + starts & 3.51583 & 2.296 & 8.00 & +0.1810\\

0 & + starts and down & 4.18522 & 2.716 & 5.97 & +0.1830\\\midrule

1 & Joint & 10.66925 & 7.113 & 9.00 & +1.1749\\

1 & + starts & 10.69872 & 7.184 & 9.00 & +1.1750\\

1 & + starts and down & 11.83996 & 7.866 & 9.00 & +1.1749\\

\bottomrule\end{tabular}\tabend
\end{table}

The displayed minima are rounded to five decimal places in percentage units. For these six cases the distance between the two certified endpoints is below 0.00000002 percentage points. Numerical precision here refers to the rounded loss table. It gives no corresponding precision for the underlying grid.\note{B22.24, exact weight and price readback, rows 2025-base, 2025-count and 2025-both.}

At zero the foresight gap binds. The causal gaps at the three witnesses are +0.1820, +0.1810 and +0.1830 MWh. At the 1 MWh witnesses the causal gaps are +1.1749, +1.1750 and +1.1749 MWh. The stricter threshold therefore requires substantially more probability movement. None of the report classes permits CB to reach 1\% of baseline EUE. Even without the two additional histograms, the separate upper bounds of 1.108 and 1.281 MWh lie well below 11.191 and 11.210 MWh, respectively.

These rows are nested within each target. Because every stronger report retains the reference and restricts the challenger, its minimum cannot be lower. The magnitude of the increase is an empirical result. At contact the onset-only restriction changes the radius by less than one hundredth of a percentage point.

\minor{Concentration and the limits of a finite guarantee}

The joint-report contact witness assigns positive mass to 147 added triples. Relative to the first sampled source of each triple, 70 have changes in net unavailable capacity without simultaneous offsets at other buses and 77 have both kinds of change. With both count histograms fixed, 359 additions receive weight, 173 of them with both kinds of change. These figures describe particular minimizing laws. The program neither minimizes the number of additions nor enforces a cap on density ratios. A low TV radius can coexist with a large change in the probability of a rare history.

For the secondary 2024a pair report, causal contact requires 2.42233\% total variation. The stored witness places 1.201\% on new triples and gives a maximum old-triple ratio of four. The minimum exposure of about 0.551\% from Section 8.2 charges movement to new combinations only. The two objectives give different answers to different planning questions. The earlier 54.98\% movement describes one exposure-minimizing witness and is not required to reach a tie. The foresight bound precludes a common reversal on that panel.

For added triples \(T\), \(p(T)=0\) implies

\[
q(T)\ \le\ \sup_A |q(A)-p(A)|\ =\ \tfrac12\|q-p\|_1.
\]

Take the set of positive coordinate changes to attain the supremum. A cap on total movement therefore implies the same cap on exposure. The converse fails when probability is moved within the old library.

An upper bound \(q_i\le Kp_i\) for finite \(K\) on every triple would prohibit all new mass, regardless of the TV budget. The ratios in Table 10 measure concentration on old triples only. They cannot serve as a global likelihood-ratio bound.\note{B22.24 location and concentration diagnostics. The comparison of the exposure and TV objectives uses the same 2024a pair report.}

Two choices in constructing a library affect how we read these distances. The first is whether to count repeated observations as distinct histories. The second is whether the same bound would survive the addition of further combinations.

If we kept each occurrence distinct, the stored 2025a contact law would appear to move 22.86\% of probability. After merging identical generator triples, it moves 3.51\%. The first number depends on the arbitrary distribution of weight among copies and is not a minimum over occurrence assignments. Every repeated triple has identical rounded losses in these tables. As a result the comparison of physical histories is invariant to how the copies are labeled.

The most important limitation is directional. Enlarging the support again while allowing zero weights on every additional combination keeps each witness feasible. Thus each verified upper distance remains an upper bound. In particular, the feasible endpoints near 3.512\% and 11.840\% are upper bounds on the corresponding minimum distances on any such superset. A lower bound requires checking every new column or otherwise bounding its price residual. Physical restrictions can also rule out the constructed laws. No number in Table 10 estimates the frequency of a real outage process.

With reports and targets fixed, write \(S\subseteq S'\) for the two sets of scenarios. Extend both the reference and a feasible witness by zero. Every old report row still integrates to its target and the TV objective is unchanged. Consequently \(r_{S'}(t)\le r_S(t)\). For an upper gap certificate the direction reverses, \(h_{S'}\ge h_S\).

A price that fails on the new cells may have to be replaced even when the old optimizer remains feasible. Conversely, adding an event-rate restriction can exclude that optimizer. Any proposed use of a radius needs to say which of these changes has occurred.\note{Zero extension with unchanged report targets and the same old scores is essential. No claim is made for a refitted reference process.}

A less visible assumption concerns the targets themselves. A weekly histogram calculated from a sample is unlikely to reproduce the population frequencies exactly. How much of the preceding guarantee depends on treating the reported frequencies as exact?

\major{Report precision}{How precise must the reports be?}

Under the exact reports in Table 10, CB could never lead by 1\% of baseline EUE, even with unrestricted probability movement on the expanded library. We now allow a small discrepancy in each report and ask how much probability the additional combinations would need for such a lead. We limit total movement as well, so the answer cannot depend on wholesale redistribution. A transfer between two old histories can change a report without putting any weight on a new history. A transfer to a new combination in the same weekly bin can leave the binned report unchanged.

Return to the August 2025a panel at 250 MW resolution. Its original 11,034 distinct triples carry the empirical product law \(p\) from 13,824 occurrences. The 8,706 added triples form a set \(N\) with \(p(N)=0\). As before, let \(G_i\) be CA loss minus CB loss, and \(B_i\) the existing-grid loss, for policy \(i\). Both are rows indexed by triples. A distribution \(q\) is admissible if

\[
B_i q=B_i p\quad(i=1,2),\qquad
\operatorname{TV}(q,p)\le 0.01,\qquad q(N)\le b.
\]

Require the same law to satisfy \(G_iq>g_i=\max(1\text{ MWh},0.01B_i p)\) for both policies for a material CB win. For CA reverse the sign of each gap. A separate distribution may be used for each direction. The two thresholds are approximately 11.191 and 11.210 MWh. The reference itself clears neither.

Write \(A_j\) for the histogram map of report \(j\). Three reports give the separate area histories. The others give the joint binned week, count of simultaneous starts and count of hours with overlapping outages. All six must satisfy

\[
D(q)=\max_{1\le j\le6}\operatorname{TV}(A_jq,A_jp)\le t.
\]

At \(t=0.0015\), a cap of 847 parts per million (ppm) on new histories rules out the material CB win. A cap of 848 ppm admits it. A material CA win needs no new histories at that tolerance. Each distribution stays close to the same six reference reports. They need not agree with one another. Moreover, a cap that excludes a material CB win still permits the reference distribution, under which neither project reaches the margin.\note{Panel from Section 8.1. Each TV distance is half the sum of absolute probability differences. One ppm is \(10^{-6}\) of probability. Data and checks in Sections 9.1–9.2.}

\minor{A bound on the weight of new combinations}

Let \(m(t)\) be the infimum of \(q(N)\) among laws satisfying the baseline, law distance, report tolerance and strict CB conditions of Section 9. The reverse question asks for the infimum \(r(b)\) of the report error when at most \(b\) can go on new histories.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 11. Minimum probability on new histories}
\tabstart
\begin{tabular}{rrr}\toprule
Report tolerance (ppm)&Lower bound (ppm)&Strict witness at most (ppm)\\\midrule
1,485 &3,744.78652 &3,744.82080\\
1,490 &2,102.32298 &2,102.32986\\
1,500 &847.32118 &847.32580\\
1,510 &231.56574 &231.56655\\
1,520 &97.44345 &97.44361\\
1,530 &7.15044 &7.15082\\
1,531 &0 &0\\\bottomrule
\end{tabular}\tabend
\end{table}

At 1,484 ppm no such law exists. Even without a separate cap on added histories the required tolerance lies between 1,484.31740 and 1,484.31745 ppm. At zero added mass the corresponding interval is 1,530.81878 to 1,530.81883 ppm. A strict CA witness needs less than 978 ppm. Hence CB determines when both alternatives become possible in this range.

Tightening the tolerance by 10 ppm from 1,500 to 1,490 increases required mass by more than 1,254 ppm. Relaxing it by 10 ppm saves about 616 ppm. A single slope would misstate the change. The interval was chosen after studying the panel. It has no claim to be a calibrated range of reporting error.

At 1,500 ppm, the witness has gaps of 11.19091475 and 11.39167435 MWh. The first exceeds its floor by about \(3\times10^{-7}\) MWh. Exact arithmetic distinguishes the signs on the stored inputs. The engineering calculation has no comparable accuracy guarantee.\note{Table 11 uses B22.32–33, the 2025a history table, 44 witness records and 43 intervals. Outward rounding is in ppm. This table uses the stored binary64 outputs before micro-MWh rounding.}

\minor{Checking the bound between reported values}

For a lower bound relax both strict gates to weak inequalities. Let \(y_j\) be prices on the bins of report \(j\). Put \(f=\sum_j y_j^\top A_j\) and \(w=\sum_j(\max y_j-\min y_j)\). Then \(f(q-p)\le wt\) because moving probability within a block changes its price by at most the price range per unit moved. A bin of zero reference probability must still be included if a new history can reach it.

For nonnegative multipliers \(\mu\) on the gates and unrestricted baseline multipliers \(\alpha\), take \(c=1_N+f+\alpha^\top B-\mu^\top G\), with \(1_N\) the indicator row. For any \(\ell\ge0\), a lower line is

\[
\begin{split}
q(N)\ \ge\ &cp-fp-\alpha^\top Bp+\mu^\top g-wt\\
&-0.01\ell-\sum_h p_h(c_h-\min c-\ell)_+ .
\end{split}
\]

Indeed, removing probability at \(h\) saves at most \(c_h-\min c\) per unit. Charge \(\ell\) to at most 0.01 removed mass, then charge the remaining positive excess to at most \(p_h\) at each donor. The remaining terms follow from the two matched means and the gates.

For an upper bound we check nonnegative rational probabilities summing to one, both means, both strict surpluses, the law radius and every bin. Between adjacent tolerances mix the corresponding laws linearly. Convexity preserves all the upper constraints and linearity preserves strict surpluses. The maximum gap between this chord and the maximum of zero and the two endpoint lower lines occurs at an endpoint or line intersection.

The largest gap over 1,485–1,531 ppm is below 3.791 ppm of mass. For \(r(b)\) invert each positive-price line and take the maximum with the expanded lower bound. Mix strict witnesses at their actual masses and test the resulting chords against every lower-line crossing. Over \(0\le b\le0.01\) the maximum gap is below 0.357 ppm of tolerance. These enclosures quantify numerical uncertainty for a fixed catalog.\note{All 118,440 stored loss cells were finite. Multiplying each by \(2^{50}\) recovers exact integers. The histogram counts are 1,322, 1,321, 1,355, 2,957, 4 and 169 on the expanded library.}

The rapid change in Table 11 raises a mathematical question. Do a few particular histories account for the entire effect? Appendix D shows why a small collection can suffice for the first change in the bound even when a much larger set is needed for the full range. For the planning question, the more immediate issue is whether actual failure and repair behavior would justify the probabilities used here.

\major{Outage processes}{Do simulated outage processes support a choice?}

A distribution chosen to make CB attractive answers an objection about the information in the report. A planner also needs to know whether a plausible failure and repair process would support CB before observing its consequences. We first use rates estimated from another region to restrict the distribution and ask whether two distributions that satisfy those rates can agree on a report yet favor opposite projects. We then generate outages directly from those rates. This change of experiment matters because a rate constraint can leave many possible patterns of simultaneous failures.

The ERCOT reserve margin studies by Newell et al. (2018) and Carden and Krasny Dombrowsky (2021) report asset-class estimates from different GADS periods. Their tables include partial outages. We represent a unit by a binary hourly chain, which is a modeling choice. For each class the following entries give mean hours to failure and repair.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Mean hours to failure and repair by generator class}
\tabstart
\begin{tabular}{lrrr}
\toprule
Class & Units & 2015--17 & 2018--19\\
\midrule
Gas combined cycle & 10 & 3182 / 27 & 1312 / 32\\
Gas combustion turbine & 27 & 1486 / 66 & 967 / 74\\
Coal steam & 16 & 863 / 38 & 833 / 39\\
Nuclear & 1 & 7580 / 339 & 16467 / 330\\
\bottomrule
\end{tabular}\tabend
\end{table}

We keep the benchmark parameters for the remaining 19 oil units in the simulations. Neither transfer estimates their behavior. The four pairs are common to the modeled units in each class. The two periods draw on the same research program. They do not constitute two independent regional validations.

For mean durations \(f,r\), the hourly up-to-down transition probability is \(1/f\), the return probability is \(1/r\), and initial down probability is \(r/(f+r)\). This preserves the marginal stationary distribution. It says nothing about a weather-dependent transition law or the joint stationarity of a correlated fleet.\note{ERCOT reserve margin studies, Table A1-4 in each report, PDF pages 62 and 66. B22.26, src/rebuild.py, inputs.}

\minor{What transition rates leave unspecified}

For one class let \(U,D\) count exposed up and down unit-hours over the 167 observed transitions. Let \(N_f,N_r\) count failures and restorations. The two restrictions per class in the fitted-law experiment are

\[
f\,\E N_f=\E U,\qquad r\,\E N_r=\E D.
\]

The expectations are linear in the history weights. The ratios are pooled over exposed hours. They do not constrain every conditional probability. Indeed the four counts are functions of local generator paths, so two laws with identical area inventories already agree on them. The earlier fixed inventory fails these external equalities. Changing the law within that inventory cannot repair the mismatch.

In the expanded 2025a library, allow both laws to select a common area inventory and a common joint distribution of 250 MW traces. Keep the two baseline means at 1,119.091 and 1,120.958 MWh. On the first transfer the verified original-support law gives gaps of \(+11.854\) and \(+11.958\) MWh. Its companion using additions gives \(-11.854\) and \(-12.244\) MWh. Each advantage clears one percent of its policy's baseline. Positive favors CB throughout.

The pair is separated by 17.942\% total variation. Its two laws occupy just 120 and 122 distinct triples. The later rates also admit an example. When oil units instead borrow gas parameters, the particular search found only a 3.14 MWh weakest advantage. A search that falls short supplies no exclusion.

These examples demonstrate the limitation of pooled transition constraints. They leave open how much of the original probability distribution can survive calibration and what happens under direct sampling.\note{B22.26, receipts/all.log, rows 2025a-old-1-128 and variants. Each law uses the same weights for both policies.}

To quantify how far the calibrated examples move, we distinguish three distances. A small difference between two distributions constructed after calibration need not put either of them close to the original one.

Let \(P\) denote the original 2025a law. Let \(p\) use the original support and \(q\) the expanded support. Both satisfy the transferred equations and maintain the original baseline levels. In a reversal they match each other on reports, but the common report can vary. Cap old masses at \(kP_i\), each addition at \(k/13{,}824\) and total additions at ten percent. The last row removes all three limits.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\tabstart
\begin{tabular}{lrrr}
\toprule
Limit & Calibration & CB to CA & CA to CB\\
\midrule
4 or 16 & Infeasible & --- & ---\\
64 & 65.1754\% & Excluded & Excluded\\
128 & 58.5324\% & 10.4576\% & 13.2976\%\\
512 & 53.2077\% & 9.6160\% & 12.4059\%\\
None & 52.8046\% & 9.6160\% & 12.3736\%\\
\bottomrule
\end{tabular}\tabend
\captext{Table 12. Calibration minimizes TV from the original law without a ranking constraint. Directional columns minimize pair TV subject to opposing one-percent advantages.}
\end{table}

At 128, the closest CB-to-CA pair is 99.06\% and 99.18\% from \(P\). Optimizing proximity to \(P\) separately over all reversing pairs gives minimum displacement of \(p\) equal to 76.68\% in that direction and 89.42\% in the other. A small distance between fitted laws can therefore coexist with poor overlap with the original law.

The comparison uses bounds on simultaneous start frequency, start hours, overlapping down hours and weeks with at least 24 such hours. Their componentwise ranges come from two synthetic samples of 8,192 weeks each. Tightening each range to its middle fifth and fixing mean oil down hours changes the 128 result to 10.4580\% for CB to CA. Neither the caps nor the coincidence ranges have been identified from common-cause event records.\note{B22.27, summary.json, near.json and sensitivity.json. Exact feasibility and corrected dual bounds concern rounded losses.}

\minor{Holding the reported distribution fixed}

For every feasible cap, take one calibration solution minimizing the distance to \(P\). Fix its area inventories and entire joint binned report. Permit either candidate law to use the expanded library, relax the concentration and coincidence restrictions, and retain the two baseline means. The following enclosures on the foresight gap suffice to rule out opposite material signs under both policies.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\tabstart
\begin{tabular}{lrr}
\toprule
Report source & Lower (MWh) & Upper (MWh)\\
\midrule
64 & 38.389 & 39.095\\
128 & $-3.250$ & $-2.446$\\
512 & $-26.956$ & $-25.621$\\
Uncapped & $-27.813$ & $-26.353$\\
\bottomrule
\end{tabular}\tabend
\captext{Table 13. Outward rounded dual enclosures on four different reports.}
\end{table}

The sign itself differs between reports. At 128 even the largest magnitude in the enclosure falls below the materiality cutoff. At 64 it clears the margin for CB under foresight throughout the relaxation. Foresight alone cannot certify a joint investment recommendation. A projection onto a polytope in total variation need not be unique, so these four choices do not exhaust all minimizing reports.

We now generate outages from the transferred parameters directly. Each simulated week receives equal weight. The process supplies a reference before the score is computed. A finite sample need not satisfy the eight empirical identities exactly, even when sampled from a process with the corresponding marginal transition probabilities. Enforcing them again would change the question.\note{B22.27, anchors.py and results/fixed files. The new simulation design appears in B22.28, LOCK.md.}

\minor{Direct simulation on five calendars}

We use August 8--14 of 2021 through 2025. Each week pairs its historical demand, hydro and renewable inputs on the same hourly clock. We carry forward the frozen gains and capacity limits. In all five years we floor negative hydro output at zero. The SRP series contains 30, 4, 13, 0 and 7 such readings in calendar order. No required reading is missing in these windows. The calendars have appeared in earlier analyses. Only the outage streams are new and independent across years.

For each year generate 256 independent blocks of three tapes. The two rate periods use the same underlying random numbers. Each tape supplies initial conditions and transition draws for all 73 units.

\begin{itemize}

\item \kw{Independent (I).} Each unit uses its own uniforms.

\item \kw{Fleet (F).} With probability 0.75 at each hour all units use the same uniform for failure. Apply an independent sharing switch and uniform for restoration. The first failure draw initializes the units at their stationary marginal probabilities.

\item \kw{Area (A).} Keep the first area of each F tape. Rotate the second and third areas forward one and two tapes within that block, respectively, with wraparound.

\end{itemize}

The rotation retains the exact inventory of unit paths within each area, including every onset and restoration. Different areas of an A history use independent tapes. Across histories in its block, A reuses the same underlying fleet draws. A change in the F versus A gap is therefore attributable to cross-area coupling within the design. The two processes can have very different baseline losses. They need not preserve the same joint binned report.\note{B22.17 and B22.18, data and src/build.py. B22.28, src/sim.py and receipts/quality.log. The sharing probability is a stress assumption.}

\minor{A common decision rule for both policies}

Let \(B\) be existing-grid weekly unserved energy and \(G\) the CA minus CB loss. For direction \(s=+1\) (CB) or \(-1\) (CA) form the block average of the paired observations

\[
Z_s=sG-0.01B.
\]

The subtraction takes place before estimating a standard error. The baseline is random, and both upgrades and both policies see the same histories. Treating the 768 observations as independent would lose the block pairing. The inferential unit is the three-tape block.

For each margin compute \(\bar Z_s-c\,\widehat{\sigma}_s/16\), where the standard deviation is over 256 block means. For 30 combinations of calendar, rate period and process, two policies and two directions, the one-sided Student cutoff at \(1-0.05/120\) with 255 degrees of freedom is 3.382. A second calculation uses 20,000 sets of independent Gaussian multipliers on centered blocks, reusing multipliers for every contrast within a year. Its 95th percentile of the maximum standardized sum is 3.057. We require both lower limits to be positive under both policies in one direction. Otherwise we abstain.

For independent units no sampled history in any year or period produced loss above \(10^{-6}\) MWh. Several standardized margins thus have zero denominators. We identified this after the first computation stopped, assigned zero contributions to the degenerate coordinates in the multiplier calculation, kept all 120 in the Student correction and abstained on these cells. The observed zero cannot certify zero population risk. Even 768 independent draws with zero events leave a one-sided 95\% upper event probability of \(1-0.05^{1/768}\), about 0.39\% for one cell. That bound says nothing about severity.\note{B22.28, src/report.py and results/decisions.json. Both simultaneous procedures approximate sampling uncertainty conditional on a scenario model. Neither is an exact heavy-tail guarantee.}

In Table 14 the penultimate column gives the project whose estimated advantage clears the margin under both operating policies. The last column shows whether the evidence still supports that choice once we allow for sampling uncertainty.

Each entry in the table gives the average CA minus CB loss in MWh for foresight and causal dispatch. In the Arm column, F denotes sharing across the fleet. A keeps only within-area sharing. Dashes retain unresolved cases. All ten independent-unit cases also remain unresolved.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\tabstart\renewcommand{\arraystretch}{1.10}
\begin{tabular}{llcrrcc}
\toprule
Year & Rates & Arm & Foresight & Causal & Point & Decision\\
\midrule
2021 & Early & F & $58.86$ & $60.08$ & CB & --\\
2021 & Early & A & $4.68$ & $4.68$ & CB & --\\
2021 & Late & F & $52.68$ & $53.56$ & -- & --\\
2021 & Late & A & $64.94$ & $65.04$ & CB & CB\\
2022 & Early & F & $33.76$ & $37.44$ & -- & --\\
2022 & Early & A & $-9.00$ & $-8.89$ & CA & --\\
2022 & Late & F & $40.04$ & $42.49$ & -- & --\\
2022 & Late & A & $3.76$ & $3.81$ & -- & --\\
2023 & Early & F & $72.20$ & $73.39$ & CB & CB\\
2023 & Early & A & $4.12$ & $4.17$ & CB & --\\
2023 & Late & F & $47.03$ & $48.99$ & -- & --\\
2023 & Late & A & $34.18$ & $34.75$ & CB & --\\
2024 & Early & F & $62.06$ & $64.84$ & CB & --\\
2024 & Early & A & $4.18$ & $4.23$ & CB & --\\
2024 & Late & F & $81.60$ & $82.54$ & CB & --\\
2024 & Late & A & $53.23$ & $53.16$ & CB & CB\\
2025 & Early & F & $107.55$ & $110.17$ & CB & CB\\
2025 & Early & A & $-9.68$ & $-9.38$ & CA & --\\
2025 & Late & F & $84.70$ & $86.71$ & -- & --\\
2025 & Late & A & $68.58$ & $69.13$ & CB & --\\
\bottomrule
\end{tabular}\tabend
\captext{Table 14. Early and late denote 2015--17 and 2018--19 calibration periods. The year labels refer to matched benchmark calendars.}
\end{table}

Four of 30 combinations support CB. Neither apparent CA lead survives adjustment. A positive gap by itself is insufficient. In 2025 under the later fleet process, the foresight advantage of 84.70 MWh falls short of the corresponding 115.11 MWh threshold.\note{B22.28, results/decisions.json. Panel size is 23,040 weekly process realizations, with common draws across comparisons.}

\minor{Why the baseline changes with dependence}

In 2025 under the early rates the fleet model gives mean foresight losses of 4,802.06 MWh on the existing grid. Rotating whole areas across independent tapes reduces the baseline to 743.53 MWh. The investment gap moves from \(+107.55\) to \(-9.68\) MWh. These estimates exceed their respective relative margins in opposite directions. Only the fleet estimate supports a decision. Calling this a replicated reversal would ignore sampling error and the change in the baseline.

A second family of 70 two-sided comparisons pairs the two rate periods in each arm and compares F with A and A with I within each period, for each year and policy. We use a Bonferroni Student calculation on block differences. Under the early rates, the F minus A change in the gap is positive beyond the adjusted interval threshold in all five years under both policies. Under the later rates only 2022 clears this test under both policies. In A, moving from the earlier to the later rates shifts the gap toward CB under both policies in every year except 2022 at that threshold.

These comparisons concern the gap itself. For example, an increase in the gap need not exceed one percent of the new baseline. The tests do not identify the physical frequency of common shocks. The same switch can align small and large units across the entire fleet without regard to weather, fuel delivery or site. Independent and shared cases bracket assumptions, with no claim that they bound field behavior.

In the 2023 early fleet cell, the smaller simultaneous lower margin above one percent is only 0.27 MWh. Its sign depends on the simulated sample. A second draw tests precisely this vulnerability.\note{B22.28, results/paired.json and decisions.json. Secondary interval family reported separately.}

How much room would remain for a change of ranking if we held the fleet-wide report fixed, including the baseline losses? Returning to the distance calculation of Section 8 lets us answer this question on the newly simulated histories.

For each calendar and transfer we take the 768 F slots as the reference. Allow redistribution over the distinct generator triples actually scored in F or A. Preserve all three area inventories, both baseline means and the distribution of joint weekly traces in 250 MW bins at their F values. Replicate the calculation without the bin restriction. The decision threshold for this finite optimization is weak inequality at one percent, using integer micro-MWh scores.

Write \(p\) for the reference masses. Split a candidate into retained and added masses \(u+v\) with \(0\leq u\leq p\), \(0\leq v\leq 1-p\). Minimize \(\sum_i v_i\) subject to the report equalities and both policy inequalities in the chosen direction. For fixed candidate masses retaining the smaller of original and final mass at each atom is optimal. The objective therefore equals total variation.

Among ten reports, five already permit CB to clear both margins at zero distance. In the other five neither project can clear both. CA is excluded in all ten. The result is unchanged without the bin restriction. Thus the 40 directional problems yield ten zero distances and 30 exclusions. No positive finite distance to a new material winner was observed.

The merged libraries contain 1,498 to 1,524 distinct triples. Only 319 to 430 newly introduced triples per library have a joint bin trace present in F. Between 198 and 306 of the 768 reference slots occupy traces represented by just one distinct triple. Their mass cannot move under that report. Removing bins removes that particular obstacle but leaves a small subset of possible recombinations. The exclusion applies only to the union scored here. Section 8 illustrates why enlarging the support may overturn it.\note{B22.28, results/shift files and receipts/replay.log. An integer price check reconstructs all 40 outcomes without calling the optimizer.}

\minor{Repeating the decisions on fresh draws}

The four decisions in Table 14 hinge on the simulated outages drawn for each calendar. To check their dependence on those draws, we included all four in a broader group of eight candidates selected after the first analysis for a second sample. We retained every positive multiplier decision for CB and both one-percent point leads for CA. The direction was set before taking 256 new blocks per comparison. We kept the original Student cutoff and required the multiplier check on the new sample as well. This selection is conditional on the first screen. There are no new weather years in this stage.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\tabstart
\begin{tabular}{llccrrr}
\toprule
Year & Rates & Arm & Test & First & Fresh & Lower\\
\midrule
2021 & Late & A & CB & 64.94 & 57.10 & 19.61\\
2022 & Early & A & CA & $-9.00$ & 2.41 & $-23.68$\\
2023 & Early & F & CB & 72.20 & 59.90 & $-13.81$\\
2023 & Late & A & CB & 34.18 & 30.13 & $-4.48$\\
2024 & Late & A & CB & 53.23 & 40.98 & 8.26\\
2025 & Early & F & CB & 107.55 & 95.85 & $-7.81$\\
2025 & Early & A & CA & $-9.68$ & $-16.04$ & $-30.15$\\
2025 & Late & A & CB & 68.58 & 37.07 & $-30.13$\\
\bottomrule
\end{tabular}\tabend
\captext{Table 15. First and fresh are signed foresight gaps in MWh. Lower is the smaller of the two fresh policy lower limits for the proposed winner after subtracting the one-percent threshold.}
\end{table}

Only the 2021 and 2024 later-rate A decisions survive both stages. The two initial fleet decisions retain positive point gaps but fail the second uncertainty test. In 2022 the apparent CA lead changes sign. In 2025 its sign persists without sufficient precision. The replication tests stability under new Monte Carlo draws and cannot establish a frequency of correct selection.\note{B22.28, HOLDOUT.md, results/confirm.json and receipts/check\_confirm.log. Secondary panel size is 6,144 process weeks.}

A methodological review raised an alternative explanation. If the reference baseline is high, perhaps no meaningful mass can move to the A histories. We tested that explanation after the primary analysis. With \(S_F\) the distinct fleet triples, maximize

\[
\sum_{i\notin S_F} q_i
\]

over the same union of scored triples. Always preserve local path inventories. Vary the baseline and bin restrictions. There is no constraint on the winner in this diagnostic.

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\tabstart
\begin{tabular}{llrr}
\toprule
Joint bins & Baselines & Smallest & Largest\\
\midrule
Held & Held & 33.59\% & 49.87\%\\
Held & Free & 33.59\% & 49.87\%\\
Free & Held & 55.86\% & 65.89\%\\
Free & Free & 97.66\% & 99.74\%\\
\bottomrule
\end{tabular}\tabend
\captext{Table 16. Range of maximum mass on A-only triples across the ten reference reports. Rational feasible values and dual bounds agree to the displayed precision.}
\end{table}

With joint bins, the two baseline restrictions leave this maximum unchanged to the displayed precision in every case. Without bins, the restrictions substantially reduce the maximum. They can still affect which histories receive mass at a given total. The result rules out simple immobility. It does not show that the added histories include the combinations most damaging to one upgrade.

All material signals in these simulations came from scenarios with unusually strong assumed sharing. The synthetic dependence mechanism has no estimated field frequency. Two selected results replicated, each under the same rate period and coupling rule. None supports a choice across all years and processes. We would seek cause-coded unit outages and exposure, estimate conditional hazards outside the test calendars, then evaluate a frozen decision rule on unseen years before using this evidence to choose a project.\note{B22.28, src/overlap.py and results/overlap files. Exploratory calculation after Co-Scientist review.}

We checked the simulations at two levels. The first concerns the identity of the calendar and the outage paths used across designs. The second concerns numerical agreement in the dispatch calculation.

The primary panel contains 23,040 simulated week realizations. The secondary panel adds 6,144. Each is evaluated under three grid designs and two storage policies. The 29,184 realizations are paired and clustered. They are neither independent weather observations nor 29,184 independent estimates of investment value.

The direct checker initially passed the correct demand matrix to the integrated problem but left the feasibility shortcut on the default calendar. In 2022 it disagreed by as much as 222.58 MWh in the initially checked cases. Binding the shortcut to the same calendar restored agreement without changing the saved simulation losses. We repeated checks on 57 selected primary histories and eight confirmation histories. We also checked all 72 histories in a primary batch that required tighter causal tolerances. These samples can overlap. Each comparison agreed within \(10^{-5}\) MWh. The implementations share network inputs and some numerical routines.\note{This simulation study is exploratory. The algebraic checks in Appendix B do not cover the direct simulations or their statistical interpretation.}

\major{Decision limits}{When to withhold a recommendation}
In the August 2025 example, the weekly outage report appears to settle the choice until we ask which combinations of generator histories were missing from the calculation. The original guarantee favors CA. A second distribution on the expanded library favors CB by more than 1 MWh under both operating policies, even though a planner reading the report would see exactly the same figures. The planner therefore needs to know which histories the analyst admitted when calculating the guarantee.

The size of the effect changes the interpretation. A planner requiring at least 1\% of the existing grid's expected shortfall would reject the CB claim under the exact report. With the six reports allowed to deviate by 0.15\% each and total probability movement limited to 1\%, that same claim becomes feasible between caps of 847 and 848 parts per million on the new histories. The smaller cap does not establish a material CA advantage. The reference itself clears neither threshold. A bound that excludes one project can therefore leave the planner without a choice.

In practice, the difficult quantity to defend is the probability of the combinations that the original sample omitted. The distribution that maximizes the foresight advantage for CB in Figure 5 moves 72.45\% of total probability. Even a distribution at the much smaller 3.512\% threshold in Table 10 raises the probability of some original histories eightfold. A planner who can estimate the frequency of simultaneous failures could test those concentrations directly. Class averages for failure and repair times leave considerable freedom in how the failures coincide.

There is a second reason to withhold a recommendation. In the direct simulations four combinations of calendar, rates and dependence supported CB after the initial uncertainty checks. Only two retained enough evidence on fresh draws. Both used the later rates and sharing within areas, one on the 2021 calendar and the other on the 2024 calendar. Those repetitions test Monte Carlo variability on the same calendars. They give no independent estimate of how often the assumed dependence occurs in a real fleet.

The scope of the evidence also varies across experiments. The early chronology studies used equal increments, while the main comparison used different increments. The dates, outage mechanisms and libraries changed. Section 7.3 isolates a change of report on a common library, but the fitted distributions there use the observed loss table. The July samples remain imprecise. None of these calculations establishes a population ranking or a difference in construction cost.

For a decision on an actual network, we would ask first which generator combinations the scenario model excludes and what data justify those exclusions. We would then check the ranking over the remaining distributions at a stated reporting precision and decision margin. Cause-coded onset and restoration records, unit locations and exposure times would help bound the probabilities. A test of transfer would have to freeze the projects, report and decision rule before examining complete unseen weather years, retaining every unresolved year in the denominator.

Here the evidence supports a conditional statement about reliability. A report justifies a strict choice when every distribution it permits puts the same line ahead. To act on that choice we also need a lead large enough to matter and evidence that it persists beyond the sample. Neither CA nor CB meets those requirements across the conditions studied.

\appendix

\major{Numerical checks}{Numerical verification of the empirical ranges}

For the exact generator reports of Table 3, a supported triple must have each pair in the observed pair supports. Joining the pair tables therefore gives an outer set of triples. On these panels the join equals the observed triple set. For any block sharing no pair with another block, a mass on a repeated path can be split among its labels proportionally to label multiplicities, independently in each area conditional on the path.

For example if paths \(a,b\) have label multiplicities \(m_a,m_b\), their conditional-on-block pair mass is \(m_am_b/9\). Given the whole path triple, allocate uniformly and independently over each path's preimages. Summing over the third path and its labels gives mass \((m_am_b/9)/(m_am_b)=1/9\) to a particular label pair. This uses no independence of the paths. No pair is shared outside such a block, so its mass is fixed at \(1/512\). In linked components we instead use all pair rows directly.

Across all four panels repeated triples have identical rounded gaps under each policy. For a conservative upper bound we use the largest signed score on duplicate cells. For components sharing pair records, give each distinct pair a price. The sum of its three prices must dominate each signed triple score. Multiplying by the reported pair counts and normalizing gives an upper bound by the weak duality argument in Section 4.1. The blockwise maximizing choices attain the outer bounds in integer arithmetic for both signs.\note{B22.20, component bounds and 16 endpoints. The aggregate-path control uses the corresponding duplicate-aware upper bounds on the stored occurrences only.}

\minor{Dispatch recovery and rounding}

The final optimization rounds individual design losses to micro-MWh. Each gap differs from its stored floating value by at most one micro-MWh at this precision. Fixing a rounded baseline is a distinct constraint from fixing a real-valued one. The numerical certificates verify the discrete tables. They do not bound every possible dispatch solver error.

In the original library one weekly solver batch of 108 weeks required a storage master with binary charge-direction variables. Repeating the calculation with different initial cuts and grouping changed the 324 design values by less than \(6\times10^{-10}\) MWh at most. A separate shared-input check on 144 selected losses gave maximum discrepancy below \(8\times10^{-7}\) MWh. These checks are not independent physical validation.

The later support expansion used separate numerical recovery. Three 108-week groups in 2024a were checked in 36 groups of nine. The largest reported difference was below \(3.05\times10^{-9}\) MWh. Direct checks on seven 2024a and six 2025a additions differed by less than \(10^{-6}\) MWh. One causal retry used tighter feasibility tolerances. An optional monolithic mixed-integer diagnostic was interrupted and supplied no confirmation. The archive retains the failure and recovery records.

For the new bounds we store integer histogram prices and integer numerators for the prices of the two baseline rows and any cross-products. Let \(D=10^{16}\) and \(v_i\) be the combined integer price on occurrence \(i\) after multiplying histogram prices by \(D\). For the micro-MWh gap \(g_i\) set \(e=\max(0,\max_i(Dg_i-v_i))\). Then \(Dg_i\le v_i+e\) on every stored occurrence. The expectation of the right side is fixed by the report, including normalization. Dividing its uniform mean by \(10^6D\) yields an upper bound in MWh. The correction makes the sign check independent of the accuracy of the floating dual multipliers. It does not certify dispatch accuracy. Positive upper bounds alone say nothing about attainability.\note{B22.23 receipts, compare.log and direct checks. The scaling here is for gap bounds. The distinct TV price convention is given in Appendix C.}

\major{Proof scope}{Sensitivity and the scope of formal verification}

Four post hoc 2025a deletions, indices 91, 314, 364 and 410, allowed opposite point signs under the same two fixed vertex choices on each reduced panel. After omitting 91, the foresight and causal gaps were \ensuremath{-}0.257 and \ensuremath{-}0.085 under vertex 9 versus +0.030 and +0.217 under vertex 2. The pair reports agree within the reduced panel. The baseline differences fall within 1\% at point level. Every witness gap was below 0.30 MWh. None qualifies as a material reversal. A centered block bootstrap around a fitted rank-two approximation also left the smallest singular value of the three contrast columns below its 95th percentile in all eight original cases. We make no population rank inference.

Lean 4.36.0 verifies the integer-function decomposition underlying Section 4.2, mirror routing and algebraic support inequalities. The new Support22 proof gives the kernel criterion for integer report rows on a finite list with strictly positive integer reference counts. Invariance is required at every positive integer scaling of those counts. Any integer null direction can then be added after choosing a large enough scale. Conversely a competitor minus its scaled reference is a null direction. Matching report rows also implies equality of every integer linear combination of those rows, which gives the sign test under pointwise domination. These statements support the rational calculation after clearing denominators. The real row-space argument, numerical instantiations, vertex enumeration, dispatch and inference remain outside Lean. The underlying verification record maps claims to tables, declarations and checker receipts.\note{B22.20–22. The earlier dense and routing checks reside in the earlier archives. The B22.25 export covers Support22, Extension23 and Radius24 only.}

\minor{The hypotheses behind the formal results}

The Extension23 proofs cover zero weights on added support, cancellation under exchanged labels, the least constant correction for a fixed price, and the probability penalty in Section 8.1. The numerical bracket in Section 8.2 is checked externally. The sources in \texttt{anc/prior/02-ranking/} give the full statements. The separate verification records include axiom lists and replay logs.

The Radius24 declarations cover equality of positive movement and half the absolute sum under mass balance, the one-coordinate inequality and its finite sum, the price lower bound and the integer mixing estimates of Section 8.3. The limiting argument and the empirical identification of all coefficients remain outside Lean.

\proofhead{B22.25 replay.} We rebuilt the three modules twice under their recorded Lean 4.36.0 pin. The exported bytes agreed. The six checker modes accepted the same 22 proof targets in a shared export. The union of reported axioms was \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}. The verification record gives each full type, transitive axiom list and export record hash.

A negative control replaced one proof by its type. All six modes returned nonzero exits. Two crashed on that input. Nonacceptance by a crashing checker is weaker evidence than a reported type error. Official and hardened Lean checks share a kernel family. A shared export and common tool dependencies limit the independence of all six outcomes.

\proofhead{Statement review.} The price lemmas take admissible weights and inequalities as hypotheses. They do not parse any dispatch file or discover the prices. The integer mixture results supply inequalities for finite weights. Passing to real-valued limits requires the argument in Section 8.3. The support criterion assumes positivity on the list and invariance across scales. Appending zero-weight histories can violate that premise.\note{B22.25 receipts/lean, types.log, roots.json and summary.json. The B22.25 checks concern the stated declarations. They do not establish the numerical results or verify the later appendices.}

\minor{Formalizing identification over real probabilities}

Section 4.2 asks when the expected loss difference is fixed by the reports. The earlier integer result leaves a natural question about the domain of the proof. An outage probability need not be a multiple of any chosen unit. We therefore formalized the argument over the real numbers in Lean using Mathlib's linear maps and finite sums. This extension concerns the exact value of a score. A planner who only needs to know which upgrade has the smaller loss may need less information.

Let \(I\) be a finite, nonempty set of histories and \(J\) a finite set of report rows. Let \(M\colon\mathbb R^I\to\mathbb R^J\) be linear, let \(b\) be the observed report, and let \(f\colon\mathbb R^I\to\mathbb R\) be a linear score. In the application, \(f(q)=\sum_i q_iG(i)\) is the expected loss difference for a fixed operating policy. We include total mass one among the equations \(Mq=b\). Write \(\mathcal Q_b=\{q\ge0:Mq=b\}\).

\proofhead{Active histories and identification.} Suppose for each \(i\in I\) there exists a possibly different \(q^{(i)}\in\mathcal Q_b\) with \(q^{(i)}_i>0\). Then
\[
\begin{aligned}
  &f(p)=f(q)\quad\text{for all }p,q\in\mathcal Q_b\\
  &\quad\Longleftrightarrow\quad
    \exists\,a\in\mathbb R^J\quad\forall\,v\in\mathbb R^I,\qquad
          f(v)=\sum_{j\in J}a_j(Mv)_j .
\end{aligned}
\]
The right side gives an explicit interpretation of identification. Once the coefficients are known, the analyst can calculate the value as \(\sum_j a_j b_j\) directly from the report. The result asserts that such coefficients exist. It supplies no numerical coefficients for the network.

The formal proof starts by averaging the witnesses \(q^{(i)}\). Each coordinate of the average \(p\) is positive because at least one summand is positive and the others are nonnegative. Now take any \(d\) with \(Md=0\). The finite minimum
\[
 t=\min_{i\in I}\frac{p_i}{1+|d_i|}
\]
is strictly positive. Both \(p\) and \(p+td\) are feasible. If the report identifies the score, linearity gives \(t f(d)=0\), so \(f(d)=0\). Conversely, any two feasible weights differ by a vector in the kernel. This proves the equivalence between identification and annihilating the kernel.

To obtain the coefficients, choose a linear right inverse for \(M\) with codomain restricted to its range. Composing the score with that inverse defines a linear functional on the range. Its value is independent of the preimage because the score vanishes on the kernel. Extend this functional to the report space and evaluate it on each coordinate vector. Those values are the coefficients \(a_j\). The Lean declaration \texttt{OutageRanking.activeRowSpace} combines these steps. The intermediate declarations are \texttt{positiveWitness}, \texttt{smallStep}, \texttt{kernelCriterion} and \texttt{factorThroughReport}, all in the same namespace.

The support assumption has observable consequences. Consider nonnegative weights satisfying \(p_0+p_1+p_2=1\) and \(p_1+p_2=0\). The score \(p_1\) is always zero. Yet on the full three-coordinate space every combination of the two report rows assigns equal coefficients to \(p_1\) and \(p_2\). It cannot represent the score. Removing the two inactive histories restores the criterion. A second example separates value from sign. On \(p_0+p_1=1\) with nonnegative weights, the score \(p_0+2p_1\) is strictly positive but ranges from one to two. Both examples were checked in Lean.

\minor{How to verify the proof}

The source archive includes \texttt{anc/Identification.lean}. The verification script in \texttt{anc/} checks the declarations and their axioms. We retained the exported proofs separately. We used Lean 4.36.0 with \href{https://github.com/leanprover-community/mathlib4/tree/fc4f59e577feb1a4956671bc04ac18aaaf8cd842}{Mathlib v4.36.0}. Mathlib supplies the mathematical definitions and lemmas. Lean's kernel checks the resulting terms. Two clean builds produced the same proof export, identified by its SHA-256 digest
\begin{center}
{\small\ttfamily e8f8431da6bca38c24c391471cf5580f2b02a61f20e8d8d4d70c975c627d5618}
\end{center}
The five declarations depend on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Official Lean and a compatible upstream build of Lean4Lean replayed the same compiled project module against its imports. Six checker modes accepted the export. The checker modes share the exporter, and official and hardened Lean belong to one kernel family. Two modes panicked on a deliberately corrupted proof, so their failures on that control are inconclusive. A separate control gave clean rejections by both module readers when a dependency's universe parameters changed.

The earlier proof sources are in \texttt{anc/prior/}. Of 454 earlier named targets, 11 concern pair reports and routing, 22 form the original Appendix B package, 88 support intermediate bounds, and 333 concern the later analysis. All were loaded alongside Mathlib with their type and axiom reports. Of the last group, 312 check explicit lists of inequalities used in Appendix E. These counts measure the coverage of particular declarations. The mathematical reduction to those lists, the completeness of the enumeration, the dispatch simulations and the statistical interpretation remain separate arguments.

\major{Distance bounds}{Reconstructing the distance bounds}

The second implementation starts with the 73 unit IDs in each August input. It reads bus IDs and nameplate MW from the archived generator table, checks integral kW, and multiplies the binary down masks by these capacities. On all 13,824 original slots per panel it compares the 168 reconstructed three-area totals to the stored totals.

For example, the first slot has path IDs \((0,0,0)\) in both panels. Its initial unavailable capacity in kW is \((75{,}000,0,32{,}000)\) in 2024a and \((475{,}000,505{,}000,0)\) in 2025a. All six rounded losses at this slot are zero. The area IDs are local to their respective panels.

Collapse repeated triples before computing any prices. Check identical rounded losses on every copy. Build each added bin sequence from its own unit masks. In 2025a use the joint 250 MW week, with and without the count controls. In 2024a use the three pairwise 62.5 MW weeks and the 500 MW peak and hourly histograms. Both retain exact area inventories and two baseline rows.

For every candidate verify rational nonnegativity and normalization. Sum changes by category, including the categories omitted from the price matrix. Each sum must be zero. Verify that the two baseline changes are zero and the required policy gaps meet their thresholds. These checks establish upper endpoints without invoking an optimizer.\note{B22.25 src/audit.py and receipts/audit.log. The audit reuses archived scores and candidate weights. It is a second calculation of the certificates, not an independent simulation.}

\minor{A lower bound from integer prices}

Use integer micro-MWh for each loss and \(K=10^{26}\) as the price denominator. Let \(a_i\) combine categorical prices multiplied by \(10^{16}\) and baseline prices times integer baseline losses. Let \(b_s\le0\) price the required gaps \(G_{is}\), with the target \(t\) also expressed in micro-MWh. Define

\[
w_i=a_i+\sum_s b_s(G_{is}-t),\qquad c=-K-\min_i w_i.
\]

Then \(E_q[w+c]\le E_p a+c\) for any feasible challenger, and all translated prices are at least \(-K\). Applying the coordinate inequality in Section 8.3 to \((w_i+c)/K\) gives

\[
r(t)\ \ge\ \frac{-E_p a-c-E_p[(-w-c)_+]}{K}.
\]

The translation may be negative. After centering the threshold rows, allowing only upward shifts can leave an unnecessarily loose bound. This mattered at the nonzero targets in the reconstruction.

For 2025a without additional counts, outward rounding gives

\[
0.03511868679 \le r(0) \le 0.03511868688 .
\]

All nine intervals have width below \(2\times10^{-10}\) in probability units. The nine comprise three report choices at zero and 1 MWh, two supplementary 1.001 MWh tests, and the causal contact test in 2024a. Every inequality is rational once the rounded table and price coefficients are given.\note{B22.25 receipts/bounds.json gives the exact fractions. The earlier implementation prices occurrences before grouping. The new implementation groups first.}

\major{Support expansion}{Which new histories change the bound?}

Section 9 allowed thousands of additional histories. The question here is whether a much smaller subset can have the same effect. We distinguish the first improvement in the required reporting tolerance from the improvement over a whole range of probability budgets. The distinction follows from finite linear programming and does not require any particular outage model.

For this theorem use weak gates. Keep all rows of the finite linear program fixed, including bins reachable only by new histories. Let \(x\) include original masses and the common auxiliary variables. Let \(z\) be masses on a chosen subset \(S\) of new histories. In standard form the minimum tolerance at cap \(b\) is

\[
r_S(b)=\min\{c^\top x+d^\top z:Mx+Az=h,\ x,z\ge0,\ {\bf1}^\top z\le b\}.
\]

Here \(A\) denotes new columns, and \(c,d\) denote objective coefficients. Assume the original problem is feasible with finite value \(r_0\), and the tolerance is bounded below. Write

\[
Y=\{y:M^\top y\le c\},\qquad F=\{y\in Y:h^\top y=r_0\}.
\]

Set \(v_i(y)=a_i^\top y-d_i\) for column \(a_i\), and \(L_S(y)=\max(\{0\}\cup\{v_i(y):i\in S\})\).

\proofhead{Proposition D.1. Initial rate} The right-hand rate of decrease is \(\lambda_S=\min_{y\in F}L_S(y)\). For every \(b\ge0\), \(r_S(b)\ge r_0-b\lambda_S\), with equality on some interval of positive length starting at zero. In particular zero rate precludes any improvement.

\kw{Proof.} Duality gives the maximum of \(h^\top y-bu\) over \(y\in Y,\ u\ge L_S(y)\). Project onto \((u,h^\top y)\). The resulting polyhedron lies in \(u\ge0,\ h^\top y\le r_0\), contains no line, and has finitely many vertices. The leftmost point on its highest face is \((\lambda_S,r_0)\). It gives the lower bound. No recession direction improves the objective for \(b\ge0\). Every lower vertex has a positive intercept gap, so none can dominate this point for sufficiently small positive \(b\). At rate zero the old solution and the lower bound coincide for all caps. \(\square\)

This is ordinary directional sensitivity of a fixed linear program. A single optimal price can overstate the rate. Improving mixtures of columns under degeneracy have close precedents in Ho (2000) and Desrosiers et al. (2013).\note{For the strict infimum at fixed cap, mix a weak optimum toward a strict old law if one exists. For the inverse at fixed tolerance the strict witness must satisfy that tolerance. At equality one must test strict feasibility separately.}

\minor{How many histories determine the initial rate?}

Let \(d_F\) be the affine dimension of \(\{(v_i(y))_{i\in S}:y\in F\}\). A small set can preserve the first rate without reproducing the rest of the curve.

\proofhead{Proposition D.2. Preserving the initial rate} If \(\lambda_S>0\), some \(S'\subseteq S\) of at most \(d_F+1\) histories satisfies \(\lambda_{S'}=\lambda_S\).

\kw{Proof.} For \(0\le a<\lambda_S\), intersect the image above with the half-spaces \(v_i\le a\). The intersection is empty. Helly's theorem in the affine hull gives an empty intersection for some \(d_F+1\) or fewer constraints. Along a sequence \(a\uparrow\lambda_S\) a single subset recurs infinitely often. Its rate is at least \(\lambda_S\), and inclusion gives the reverse inequality. \(\square\)

\proofhead{Sharpness with binary reports.} Take \(k\ge2\) reports. Two original histories \(o,h\) report all zeros and all ones respectively, each with probability \(1/2\). New history \(i\) reports zero only in block \(i\). Write \(z_i=q_i\) and \(u=q_h+\sum_i z_i-1/2\). The discrepancies are \(|u-z_i|\). Give \(o\) score \(-C/2\) and all other histories \(C/2\) in both policies, with baseline 100 MWh. The weak gate becomes \(u\ge a=1/C\), where \(0<a<\rho\le1/2\) and \(\rho\) is the law TV cap.

Missing any one history leaves a discrepancy at least \(a\). With all present and \(0\le b\le a\), averaging yields \(r_S(b)\ge a-b/k\). Set \(u=a,\ z_i=b/k\) for equality. The law moves exactly \(a\) from \(o\). Thus all \(k\) histories are necessary even to improve on the old value.

At the old optimum the \(k\) positive discrepancy rows are tight, their opposite rows slack. After eliminating normalization, stationarity in tolerance gives arbitrary nonnegative prices summing to one. Stationarity in \(u\) gives unit gate price. The violation vector is precisely the price simplex, of dimension \(k-1\). Its extreme prices would each overstate the rate by a factor of \(k\).\note{The example concerns a constructed measurement system. Its number of indispensable histories is unrelated to the nominal size of the 2025a panel.}

\minor{Preserving a whole interval}

A planner may need to know whether the same histories can explain the ranking for every threshold in a stated range. There is a finite criterion for a closed, feasible linear model.

\proofhead{Proposition D.3. Common support} Include both endpoints of a closed budget interval and every change of slope of the full value function there. A subset preserves the full function if and only if it contains the new support of some optimal witness at each of these budgets. The smallest such subset minimizes the size of the union over one choice of optimal witness per budget.

\kw{Proof.} Necessity follows by attainment in the restricted problem. For sufficiency, the restricted value cannot be smaller than the full value. Interpolating successive witnesses bounds it above by the chord between their full values. The full function is affine there, so both inequalities are equalities. Taking the smallest possible union proves the last assertion. \(\square\)

\proofhead{A one-dimensional counterexample to extrapolation.} Keep the two old atoms, scores and gate of Appendix D.1. Use just one binary report. All \(k\) new histories report zero, with individual caps \(z_i\le a/k\). The discrepancy is \(|u-\sum_i z_i|\). For any subset \(S\) and \(0\le b\le a\),

\[
r_S(b)=a-\min(b,|S|a/k).
\]

The gate and caps give the lower bound. Set \(u=a\) and allocate the indicated mass within the caps to achieve it. At zero added mass each individual cap is slack, so its price vanishes. The positive discrepancy row has unit price. Thus the violation vector is fixed, \(d_F=0\), and one history preserves the initial rate. All \(k\) are needed to reach zero error at \(b=a\) for the closed problem. At that point the gate can bind.

The preceding example uses individual caps only to establish the distinction. No such caps enter Table 11. The checked chords in Section 9.2 enclose the benchmark value without locating every change of slope, so they cannot settle its exact minimum support cardinality.\note{These propositions concern finite linear models. They do not identify which outage sequences can be generated by a physical failure and restoration process.}

\major{Nine policy scores}{A related extremal problem for nine policy scores}

Appendix D counted histories while holding the reported quantities fixed. A different counting question arises if one wants to combine observations of several policies into a few linear reports. To isolate that question, replace the two storage policies by nine abstract scores and consider signed changes in each. A row collects one linear combination of those changes. A sign probe chooses the direction of each score independently. We normalize the total absolute weight across rows and ask how small the largest response can be, and how many rows are needed to reach that value. The resulting bound concerns an abstract matrix. It supplies no sensor count for the grid.

\proofhead{Proposition E.1. A finite bound} Let \(J_9\) minimize the number of nonzero rows of a real matrix \(A\) with nine columns, \(\sum_{ij}|A_{ij}|=1\), and

\[
\max_{\epsilon\in\{\pm1\}^9}\|A\epsilon\|_1=35/128.
\]

Then \(57\le J_9\le80\). We require exact attainment of the norm bound. The argument allows signed transfers and uses the norm formulation studied by Bluhm et al. (2020, Section 11).

\proofhead{Equality for an individual row.} Normalize each nonzero row by its absolute mass, writing its signs \(v\) and absolute weights \(w\). The expected absolute projection under uniform signs is convex and permutation invariant, so is minimized at equal weights, where a binomial sum gives \(\binom84/256\). Equality of the maximum with this average forces every row to be minimizing and the response to be constant. At each probe the average over permutations of the weights has the strict sign of the majority (after absorbing row signs). Equality in the triangle inequality means each permuted projection has that weak sign. Equivalently the four largest weights have sum at most half.

Fold opposite signs together, with edges for single flips. This gives 256 vertices of degree nine with no triangles (three flips cannot yield zero or nine odd coordinates). Scale each row mass by 256 to \(p\), and set \(D_i=p(1-8w_i)\). Their sum is \(p\) and any four sum to a nonnegative number. The row is a signed combination of equal-weight rows omitting coordinate \(i\), with coefficients \(D_i\) in scaled units, since \(\sum_{i\ne j}D_i/8=pw_j\). The same holds for absolute responses by the majority sign property, even with negative coefficients.\note{The value is a binomial expectation. The row bound below uses a finite, computer-assisted inequality. Subscripts in this appendix refer to the abstract nine-column problem.}

\minor{A balance equation on 256 sites}

Take the signs modulo simultaneous negation. For a probe multiply signs coordinate by coordinate with the signs at the row center. This makes the response a function on the folded cube.

For \(H_0(\epsilon)=4\lfloor(|\sum\epsilon_i|+1)/4\rfloor\), averaging before and after flip \(i\) gives the absolute omitted sum, including zero. Thus the matrix response is convolution of \(H_0\) against center weights \(p\) plus incoming neighbor transfers \(D_i\), divided by \(2\cdot256\cdot8\). The direct Walsh transform has values \(-80,-16,16,80,560\), none zero. The balance must be constant, hence two by summation. Merge rows with the same center. At each occupied vertex choose \(s\) equal to the fourth smallest transfer. Then \(s\ge0\), \(\sum_i(s-D_i)_+\le4s\). Allocate \(z_i\ge(s-D_i)_+/4\) with sum \(s\), leaving \(x_i=D_i-s+4z_i\ge0\). With zero variables at other senders,

\[
\begin{gathered} X_v=\sum_w x_{vw},\quad p_v=5s_v+X_v,\quad D_{vw}=s_v-4z_{vw}+x_{vw},\\
p_v+\sum_{w\sim v}D_{wv}=2,\quad\sum_v p_v=256.\end{gathered}
\]

\proofhead{The cost of adjacent occupied centers.} Suppose there are \(J\le56\) occupied centers. Count occupied neighbors by \(d\), and call centers with \(d=0,1,\ge2\) isolates, leaves and hubs respectively. Let \(I,S\) be total isolate and hub weights \(s\). Write \(R=\sum_{\rm hubs}(d-1)s\), \(X=\sum X_v\), \(Q=\sum x_{vw}\) on internal directed edges, and \(P=4\sum z_{vw}\) from nonisolated centers to exterior vertices. Summing balance over centers, internal transfers contribute \(ds-4(s-z^o)+x^i\) per center where superscripts indicate exterior and interior sums. Consequently

\[
T=2J-512/5=R+3I+P+3X/5+Q\le48/5 .
\]

The isolate correction uses \(z^o=s\).

\proofhead{Existence is sufficient.} Take \(D=(9,\ldots,9)\) and \(p=81\). Both \(z=(1,\ldots,1)\) and \(z=(9,0,\ldots,0)\) have \(s=9\), the fourth smallest coefficient. Set \(x=4z\) in each case. A third representation uses \(z=0,\ x=D\). They produce identical transfers and mass. The cone description is exact as a projection. The proof needs only the existence of one representation, never uniqueness.\note{At even orders 0, 2, 4, 6 and 8 the unnormalized folded Walsh coefficients are 560, 80, \(-16\), 16 and \(-80\). One can sum over all 512 signs and divide by two.}

\minor{A global inequality}

Choose \(0\le r\le1\), set \(u=rs\) on hubs and \(u=s\) elsewhere, \(B=I_{256}+\mathrm{Adj}\), \(Y=Bu\), \(M=\sum u=256/5-(1-r)S-X/5\). Walsh characters of even size \(j\) have eigenvalues \(10-2j\), whose squares are 100 on constants and at least four on the orthogonal complement. Therefore

\[
\Phi=\sum_v Y_v(Y_v-2)\ge4\sum u_v^2+3M^2/8-20M .
\]

Retain tangent terms \(\gamma_h(y)=1-h^2-2(1-h)y\le(1-y)^2\) with parameter \(\alpha\) on hubs and \(\beta\) on leaves incident to hubs. Write \(C_*\) for their sum. These groups are disjoint. Nonnegativity of the remaining squares gives \(\sum u_v^2\ge 2M-56+C_*\). Taking the tangent of the resulting quadratic at \(256/5\) gives

\[
\Phi+26.4(256/5-M)-4C_*\ge 3616/25=144.64 . \tag{1}
\]

\proofhead{Positive contributions.} At an exterior vertex \(v\), balance implies \(Y_v-2\le4\sum_w z_{wv}\). The total allowance is \(W=P+4I\le4(9.6-R)/3\). An isolate has \(s\le2/5\). Two adjacent leaves have \(5s\le2+3s'\) and conversely, hence each has \(s\le1\). Their loads and isolate loads contribute nonpositively.

Also \(Y_v\le9+R\) outside. Start with one unit per neighbor. Any directly adjacent hub can charge its excess to its own weight. A neighboring leaf \(i\) with hub \(w\) satisfies \(5s_i\le2-s_w+4z_{wi}\), so \((s_i-1)_+\le4z_{wi}/5\). Even if several leaves share that hub, they charge at most \(s_w\) together. No such hub is directly adjacent to \(v\), by triangle exclusion. Total excess is thus at most \(S\le R\). For \(a\le R\le b\), the exterior contribution is at most

\[
gW,\qquad g=\min(9+b,2+4(9.6-a)/3).
\]

For any hub, each exterior neighbor must also cover at least \(s-2\) in allowance, by using unscaled \(s\) in the balance there. Thus \((9-d)(s-2)\le4(9.6-R)/3\). Together with \(R\ge(d-1)s\) this gives \(s\le13/4\) by substitution for degrees two and three, and directly for all higher degrees.\note{The exterior allowance charges all nonisolated exterior transfers at rate one and isolate mass at rate four. The isolate term in \(T\) has coefficient three. Substituting \(T-R\) for \(W\) would understate the exterior allowance.}

\minor{A local inequality for neighboring hubs}

At a hub of weight \(s\), let \(k\) neighbors be hubs and \(l=d-k\) leaves, with weight sums \(H,L\) respectively. Let \(A,Z\) be outgoing and incoming \(z\) to and from those hubs. The five nonnegative variables satisfy \(A\le s,\ Z\le H,\ H\le13k/4,\ (d-1)s+H\le b\). If \(k=0\) take \(A=H=0\), if \(l=0\) take \(L=0\). Balance gives

\[
\begin{aligned}
E&=3L-5s+2-H+4Z=X_v+\sum_{w\sim v}x_{wv}+4\sum_{\rm leaves\ i\sim v}z_i^o,\\
F&=2l+(4-l)s-4A-5L=\sum_{\rm leaves\ i\sim v}(X_i+x_{vi})+4z_v^o .
\end{aligned}
\]

These are nonnegative. Within one group they draw distinct amounts from \(X,Q,P\), counting each category separately. Hence \(5((d-1)s+H)+3(E+F)\le48\). Across all groups \(\sum E\le X+Q+P\).

\proofhead{Charging the other neighbors once.} For each adjacent hub \(w\), write \(h=s_w,\ a'=z_{vw},\ z=z_{wv}\), let \(l'\) be its leaf count and \(L'\) their weight, and let \(W_w\) sum \(z_{jw}\) over its other hub neighbors \(j\ne v\). Since \(D_{jw}\ge-3z_{jw}\),

\[
5h\le2+3L'+4a'-s+3W_w,\qquad
5L'\le2l'+(4-l')h-4z.
\]

We claim \(16h+10z+2s\le16+20a'+15W_w+15(d_w-2)h\).

For \(h\le1/3\), the left is at most \(26/3+13/2<16\). If \(l'=0\), multiply the first inequality by five and use \(16h+10z\le25h+h,\ h\le13/4\). Otherwise combine the two inequalities to obtain

\[
16h+12z+5s\le16+20a'+15W_w+(l'-1)(6-3h).
\]

For \(h\ge1/3\), the last term is at most \(15(d_w-2)h\), since \(d_w\ge l'+1\). The senders making up the \(W_w\) are outside the central hub and all its neighbors by triangle exclusion. Repeated senders contribute at most their single outgoing budget each. Thus \(\sum_w [W_w+(d_w-2)h]\le R-(d-1)s-H\). Summing the claim gives the additional cut

\[
31H+10Z+(15(d-1)+2k)s\le16k+20A+15b . \tag{2}
\]

The cap \(s\le13/4\) follows before applying (2). Excluding triangles makes the residual budget valid even when two adjacent hubs of the central vertex share a more distant neighbor.

\minor{A finite check of the local inequality}

Choose the row of Table 17 corresponding to the global value of \(R\). Use the same parameters for all hubs, including those at the endpoints of the intervals. Either adjacent interval can be used at a shared boundary.

For each interval the parameters below are exact decimals. With \(Y=r(s+H)+L,\ t=rs+(2+3s)/5\), define

\[
\begin{aligned} f&=Y(Y-2)+l\,t(t-2)_++26.4(1-r)s\\
&\quad -4[\gamma_\alpha(rs)+l(1-\beta^2)-2(1-\beta)L].\end{aligned}
\]

The leaf bound uses \(s_i\le(2+3s)/5\) and the nondecreasing convex majorant \(\max(0,y(y-2))\) for \(y\ge0\). On the polytope just described, including the exterior constraint with \(a\) in place of \(R\), we check

\[
f\le U(d-1)s+V(H-ks)+\omega(Z-A)+C E . \tag{3}
\]

\begin{table}[htbp]
\setlength{\parindent}{0pt}\setlength{\parskip}{2pt}
\figtitle{Table 17. Fixed parameters for each interval of \(R\)}
\begingroup\centering\fontsize{9.1}{11.5}\selectfont\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{lrrrrrrrr}\toprule
\([a,b]\)&\(r\)&\(\alpha\)&\(\beta\)&\(U\)&\(V\)&\(\omega\)&\(C\)&\(D\)\\\midrule
0–2 & .65 & .45 & .65 & 14.881 & -1.446 & 13.487 & 3.370 & 14.881\\
2–4 & 1 & .65 & .85 & 8.520 & 2.373 & 7.340 & 3.889 & 16.488\\
4–6 & .90 & .65 & .85 & 15.262 & 4.713 & 5.376 & 1.744 & 13.407\\
6–7.5 & .70 & .45 & .65 & 16.062 & 2.676 & 7.752 & .459 & 10.324\\
7.5–8.5 & .70 & .45 & .85 & 15.367 & 3.304 & 6.116 & .956 & 10.942\\
8.5–9.6 & .70 & .45 & 1 & 14.905 & 3.867 & 4.788 & 3.438 & 14.905\\
\bottomrule\end{tabular}\par\endgroup
\end{table}

The left side is convex and the right side affine. The polytope is bounded by \([0,10]^5\) since \(H\le9.6,\ s\le13/4\) and \(5L\le2l+(4-l)s\). At a vertex the active normals span five dimensions, including in lower-dimensional cases, since a common null direction would allow motion both ways. Exact elimination examines 720,720 five-row selections across 312 cases. Half-space clipping separately starts at the box, retains feasible vertices and cuts crossing edges. Endpoints of an edge share at least four active constraints and their minimal common face contains no third vertex. This enumeration matches all 6,825 case vertices. The minimum slack of (3) is \(281/1250\). Removing the square corrections makes (3) false for these prices. The Lean checks evaluate the listed integer inequalities. The two enumerators share parameters and assumptions. Neither proves the reduction.\note{To repeat the finite test, for each \(d=2,\ldots,9\), \(k=0,\ldots,d\), impose the inequalities of Appendices E.2–E.3 in \((s,H,A,Z,L)\). Include zero restrictions when \(k=0\) or \(l=0\). Discard singular selections and infeasible intersections.}

\minor{Excluding 56 rows and constructing 80}

Sum (3). Each hub weight occurs once in \(H\) per hub neighbor, and each directed internal hub transfer occurs once on each side, so both difference terms cancel. Include the exterior estimate and the remaining \(5.28X\) from (1). The left of (1) is bounded above by

\[
UR+C(X+Q+P)+g(P+4I)+5.28X \le UR+D(9.6-R)\le144 .
\]

Indeed \(C+5.28\le3D/5,\ C\le D,\ C+g\le D,\ 4g\le3D\), and the last affine bound holds at both endpoints of each interval. This contradicts (1) by at least \(16/25\). This excludes 56 or fewer rows.

\proofhead{A construction with 80 rows.} Choose representatives \(v\) with last sign positive. Label the nine coordinates by the four-bit integers \((1,2,4,8,2,12,15,15,1)\). Let the syndrome be the bitwise exclusive-or of the labels of negative coordinates. Keep the five syndromes below. Each occurs 16 times since the first four labels form a basis. Use zero-based indices and put all unspecified entries of \(z\) and all \(x\) equal to zero.

\[
\begin{array}{c|l}
\text{Syndrome}&\text{Nonzero entries of }10z\\\hline
0,\ 12& (5,10)\\
7 &(2,1),\ (3,1),\ (6,2)\\
9 &(0,2),\ (2,1),\ (3,1)\\
10 &(1,2),\ (2,1),\ (3,1)
\end{array}
\]

Each pair gives the index followed by the value. Using \(s=\sum_i z_i,\ p=5s,\ D_i=s-4z_i\), form the row \(v_i(p-D_i)/(8\cdot256)\). Direct summation gives total absolute mass one and response \(35/128\) at all 512 probes. Feasibility at 57 remains open.

\proofhead{Scope of the certificate.} Lean checked 312 groups of vertex inequalities and selected scalar steps. Vertex completeness, the signed reduction, convexity and the spectrum are mathematical and computational arguments outside the proof assistant. The 57–80 interval concerns the nine-column extremum alone. The covering and domination bounds of Gijswijt and Polak (2025) and Wu et al. (2022) give useful comparisons, but they do not establish the result for transfers of either sign.\note{B22.33, two rational enumeration procedures, direct sign sums and the 312 tables in Stars33. Official and Lean4Lean module replay checked the compiled target modules against their imports.}

\FloatBarrier\Needspace{8\baselineskip}
\markboth{References}{References}
\section*{References}
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\raggedright\fontsize{10.8}{14.3}\selectfont\setlength{\parskip}{5.4pt plus 1pt}\setlength{\parindent}{0pt}
\interlinepenalty=10000

\hangindent=1.15em Agrawal, S., Ding, Y., Saberi, A., \& Ye, Y. (2009). Correlation robust stochastic optimization. \href{https://arxiv.org/abs/0902.1792}{arXiv 0902.1792}\par

\hangindent=1.15em Bertsimas, D., \& Popescu, I. (2005). Optimal inequalities in probability theory: A convex optimization approach. SIAM Journal on Optimization, 15(3), 780–804. \href{https://web.mit.edu/~dbertsim/www/papers/ioana/Optimal-inequalities-in-probability-theory-A-convex-optimization-approach-SIAM15.pdf}{Source}\par

\hangindent=1.15em Bluhm, A., Jenčová, A., \& Nechita, I. (2020). \emph{Incompatibility in general probabilistic theories, generalized spectrahedra, and tensor norms}. \href{https://arxiv.org/abs/2011.06497}{arXiv 2011.06497}.\par

\hangindent=1.15em Carden, K., \& Krasny Dombrowsky, A. (2021). \emph{Estimation of the market equilibrium and economically optimal reserve margins for the ERCOT region for 2024}. Prepared for ERCOT. \href{https://www.ercot.com/files/docs/2021/01/15/2020_ERCOT_Reserve_Margin_Study_Report_FINAL_1-15-2021.pdf}{Table A1-4}.\par

\hangindent=1.15em Charalambous, C. D., Tzortzis, I., Loyka, S., \& Charalambous, T. (2013). Extremum problems with total variation distance and their applications. \href{https://arxiv.org/abs/1301.4763}{arXiv 1301.4763}\par

\hangindent=1.15em Desrosiers, J., Gauthier, J. B., \& Lübbecke, M. E. (2013). \emph{Row-reduced column generation for degenerate master problems}. Revised manuscript, February 5. \href{https://optimization-online.org/wp-content/uploads/2011/12/3260.pdf}{Equation 10 and pp. 6–7}.\par

\hangindent=1.15em Doan, X. V., Natarajan, K., \& Li, X. (2013). Robustness to dependency in portfolio optimization using overlapping marginals. Optimization Online. \href{https://optimization-online.org/2013/05/3876/}{Source}\par

\hangindent=1.15em Dobra, A. (2003). Markov bases for decomposable graphical models. Bernoulli, 9(6), 1093–1108. \href{https://sites.stat.washington.edu/adobra/Files/Papers/ADbernoulli.pdf}{Source}\par

\hangindent=1.15em Dobra, A., Karr, A. F., \& Sanil, A. P. (2003). Preserving confidentiality of high-dimensional tabulated data: Statistical and computational issues. Statistics and Computing, 13, 363–370. \href{https://sites.stat.washington.edu/adobra/Files/Papers/ADstatcomp2003.pdf}{Source}\par

\hangindent=1.15em Friesecke, G., Schulz, A. S., \& Vögler, D. (2021). Genetic column generation: Fast computation of high-dimensional multi-marginal optimal transport problems. \href{https://arxiv.org/abs/2103.12624}{arXiv 2103.12624}\par

\hangindent=1.15em García-Cerezo, A., Garcia-Bertrand, R., \& Baringo, L. (2021). Enhanced representative time periods for transmission expansion planning problems. IEEE Transactions on Power Systems, 36(4), 3802–3805. \href{https://doi.org/10.1109/TPWRS.2021.3067148}{DOI 10.1109/TPWRS.2021.3067148}\par

\hangindent=1.15em García-Cerezo, A., Garcia-Bertrand, R., \& Baringo, L. (2022). Priority chronological time-period clustering for generation and transmission expansion planning problems with long-term dynamics. IEEE Transactions on Power Systems, 37(6), 4325–4339. \href{https://doi.org/10.1109/TPWRS.2022.3151062}{DOI 10.1109/TPWRS.2022.3151062}\par

\hangindent=1.15em Gijswijt, D., \& Polak, S. (2025). \emph{Semidefinite lower bounds for covering codes}. \href{https://arxiv.org/abs/2504.01932}{arXiv 2504.01932}.\par

\hangindent=1.15em Gladkov, N. A., Kolesnikov, A. V., \& Zimin, A. P. (2018). On multistochastic Monge–\allowbreak Kantorovich problem, bitwise operations, and fractals. \href{https://arxiv.org/abs/1803.10447}{arXiv 1803.10447}\par

\hangindent=1.15em Gladkov, N. A., Kolesnikov, A. V., \& Zimin, A. P. (2020). The multistochastic Monge–\allowbreak Kantorovich problem. \href{https://arxiv.org/abs/2008.07926}{arXiv 2008.07926}\par

\hangindent=1.15em Grid Modernization Laboratory Consortium. (n.d.). RTS-GMLC benchmark data. \href{https://github.com/GridMod/RTS-GMLC/tree/3ece0d3725c844056132393ee252b3083dd4eab4}{RTS-GMLC at 3ece0d37}\par

\hangindent=1.15em Helly, E. (1923). Über Mengen konvexer Körper mit gemeinschaftlichen Punkten. \emph{Jahresbericht der Deutschen Mathematiker-Vereinigung, 32}, 175–176.\par

\hangindent=1.15em Ho, J. K. (2000). Computing true shadow prices in linear programming. \emph{Informatica, 11}(4), 421–434. \href{https://www.informatica.vu.lt/journal/INFORMATICA/article/314/file/pdf}{Article}.\par

\hangindent=1.15em Linial, N., \& Luria, Z. (2012). On the vertices of the d-dimensional Birkhoff polytope. \href{https://arxiv.org/abs/1208.4218}{arXiv 1208.4218}\par

\hangindent=1.15em Manski, C. F. (2022). Identification and statistical decision theory. \href{https://arxiv.org/abs/2204.11318}{arXiv 2204.11318}\par

\hangindent=1.15em Masten, M. A., \& Poirier, A. (2019). Inference on breakdown frontiers. \href{https://arxiv.org/abs/1705.04765}{arXiv 1705.04765}\par

\hangindent=1.15em Murphy, S., Lavin, L., \& Apt, J. (2020). Resource adequacy implications of temperature-dependent electric generator availability. Applied Energy, 262, 114424. \href{https://doi.org/10.1016/j.apenergy.2019.114424}{DOI 10.1016/j.apenergy.2019.114424}\par

\hangindent=1.15em Murphy, S., Sowell, F., \& Apt, J. (2019). A time-dependent model of generator failures and recoveries captures correlated events and quantifies temperature dependence. Applied Energy, 253, 113513. \href{https://doi.org/10.1016/j.apenergy.2019.113513}{DOI 10.1016/j.apenergy.2019.113513}\par

\hangindent=1.15em Neufeld, A., \& Xiang, Q. (2022). Numerical method for approximately optimal solutions of two-stage distributionally robust optimization with marginal constraints. \href{https://arxiv.org/abs/2205.05315}{arXiv 2205.05315}\par

\hangindent=1.15em Newell, S., Carroll, R., Kaluzhny, A., Spees, K., Carden, K., Wintermantel, N., \& Krasny, A. (2018). \emph{Estimation of the market equilibrium and economically optimal reserve margins for the ERCOT region: 2018 update}. Prepared for ERCOT. \href{https://www.ercot.com/files/docs/2019/01/23/2018_12_20_ERCOT_MERM_Report_Final.pdf}{Table A1-4}.\par

\hangindent=1.15em Open-Meteo. (n.d.). Historical weather API, ERA5. \href{https://open-meteo.com/en/docs/historical-weather-api}{Source}\par

\hangindent=1.15em Qiu, L., Dan, Y., Li, X., \& Cao, Y. (2023). Decision-dependent distributionally robust integrated generation, transmission, and storage expansion planning: An enhanced Benders decomposition approach. IET Renewable Power Generation, 17(14), 3442–3456. \href{https://doi.org/10.1049/rpg2.12859}{DOI 10.1049/rpg2.12859}\par

\hangindent=1.15em U.S. Energy Information Administration. (n.d.). Hourly electric grid monitor, Form EIA-930. \href{https://www.eia.gov/electricity/gridmonitor/}{Source}\par

\hangindent=1.15em Wang, W., Wang, M., Han, X., Yang, M., Wu, Q., \& Li, R. (2022). Distributionally robust transmission expansion planning considering uncertainty of contingency probability. Journal of Modern Power Systems and Clean Energy, 10(4), Article 9485107. \href{https://doi.org/10.35833/MPCE.2020.000768}{DOI 10.35833/MPCE.2020.000768}\par

\hangindent=1.15em Wu, Y.-S., \& Chen, J.-Y. (2022). \emph{Improved lower bounds on the domination number of hypercubes and binary codes with covering radius one}. \href{https://arxiv.org/abs/2203.16901}{arXiv 2203.16901}.\par

\endgroup

\end{document}